\documentclass[12pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amssymb}
\usepackage{array}
\usepackage{enumitem}
\usepackage[linktocpage=true,colorlinks,citecolor=blue,linkcolor=blue,urlcolor=blue,pagebackref]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem*{theorem*}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}[section]

\theoremstyle{definition}

\newtheorem*{hypothesis}{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\numberwithin{equation}{section}

\newcommand{\HLplus}{\hyperref[hyp:HLplus]{$(\mathrm{HL}^+)$}}
\newcommand{\HLminus}{\hyperref[hyp:HLminus]{$(\mathrm{HL}^-)$}}
\newcommand{\FFminus}{\hyperref[hyp:FFminus]{$(\mathrm{FF}^-)$}}
\newcommand{\FG}{\hyperref[hyp:FG]{$(\mathrm{FG})$}}

\hypersetup{pdftitle={The Goldbach problem and random matrix theory},pdfauthor={Travor Zihao Liu}}

\begin{document}

\title[The Goldbach problem and RMT]{The Goldbach problem and random matrix theory}

\author{Travor Zihao Liu}
\address{Department of Mathematics, Stanford University, 380 Jane Stanford Way, Stanford, CA 94305, USA}
\email{tzliu@stanford.edu}


%\date{}

%\dedicatory{}

%\commby{}

\begin{abstract}
Assuming GRH, we establish a connection between the Goldbach conjecture and the statistics of zeros of Dirichlet $L$-functions. Specifically, we study the form factor for zeros of Dirichlet $L$-functions averaged over odd characters modulo a single modulus. We prove that the leading term of the form factor agrees with the prediction from the CUE random matrix model for $|\alpha|\le 1$ and conjecture a finer asymptotic expansion for the form factor in the range $1\le|\alpha|<2$ beyond the leading term predicted by the CUE. We show that this conjecture implies the Hardy--Littlewood version of the Goldbach conjecture and that it can be recovered assuming the Hardy--Littlewood versions of the twin primes conjecture and the Goldbach conjecture. Our method also extends a known correspondence between Hooley's conjecture and the form factor to composite moduli.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

In a 1742 letter to Euler, Goldbach famously conjectured that every even integer $N\ge 4$ is a sum of two primes. In 1923, Hardy--Littlewood \cite{HardyLittlewoodPartitioIII1923} developed this into a quantitative version:
\begin{equation}
\label{eq:goldbach-sharp}
\sum_{\substack{m,n<N\\ m+n=N}}\Lambda(m)\Lambda(n)=N\mathfrak S(N)+o(N),
\end{equation}
where $\mathfrak S(N)$ is the singular series defined as
\begin{equation*}
\mathfrak S(N)=
\begin{cases}
2C_2\displaystyle\prod_{\substack{p\mid N\\ p>2}}{p-1\over p-2},&2\mid N,\\
0,&2\nmid N,
\end{cases}
\qquad
C_2=\prod_{p>2}\left(1-{1\over(p-1)^2}\right).
\end{equation*}
Since then, numerous mathematicians have made attacks toward this conjecture. Notably, Estermann~\cite{EstermannGoldbach1938} showed using the circle method that the exceptional set to \eqref{eq:goldbach-sharp} is of order $\ll N/(\log N)^A$, making the Goldbach conjecture true for almost all $N$. There are subsequent works improving Estermann's result to power saving bounds~\cite{MontgomeryVaughanExceptional1975,ChenPanExceptional1980,LiExceptionalII2000,LuExceptional2010,PintzExceptional2018}.

Apart from the circle method, the Goldbach problem was mainly approached by sieve methods. These works approximate the conjecture via almost primes $P_m$, numbers with at most $m$ prime factors. Notably, in 1920, Brun~\cite{BrunCrible1920} showed that every sufficiently large even integer is a sum of two $P_9$'s. In 1962, Pan~\cite{PanAlmostPrime1962} showed that every sufficiently large even integer is the sum of a prime and a $P_5$, and in 1973, Chen~\cite{ChenGoldbach1973} showed that the same is true with $P_2$ in place of $P_5$.

Recently, Jiamin Li and Jianya Liu~\cite{LiLiuGoldbach2026} and Gou--Wang--Xu~\cite{GouWangXuLandau2026} independently developed conditional proofs of the Goldbach conjecture. The former assumed GRH and a hypothesis on the spectrum of a certain self-adjoint operator, and the latter assumed GRH and a version of the ratios conjecture~\cite{ConreyFarmerZirnbauerRatios2008} for Dirichlet $L$-functions.

In a Zhihu post~\cite{LiZhihu2026}, Jiamin Li observed that under GRH, the Goldbach conjecture follows from
\begin{equation}\label{eq:li}
{2\over\varphi(N)}\sum_{\substack{\chi\bmod N\\ \chi(-1)=-1}}\left|\sum_{\gamma_{\chi^*}}{N^{i\gamma_{\chi^*}}\over\frac12+i\gamma_{\chi^*}}\right|^2=\log N-\mathfrak S(N)-1+o(1),
\end{equation}
as $N\to\infty$ through even integers, where $\chi^*$ is the primitive character inducing $\chi$, and $\frac12+i\gamma_{\chi^*}$ denotes a nontrivial zero of $L(s,\chi^*)$. The left-hand side is a statistic of zeros of Dirichlet $L$-functions averaged over odd characters modulo $N$. The ratios conjecture assumed by Gou--Wang--Xu likewise encodes statistics of zeros of Dirichlet $L$-functions. This raises the question of whether there is an interpretation of the Goldbach conjecture in terms of zero statistics alone. In this paper, we give an affirmative answer by relating the Goldbach conjecture to the pair correlation of zeros of $L(s,\chi)$ over odd $\chi$.

Let $\mathcal B$ be a finite multiset of real numbers with mean spacing $1$. For a test function $\phi$, the \emph{pair correlation} of $\mathcal B$ is
\begin{equation*}
\mathcal P(\mathcal B,\phi)={1\over|\mathcal B|}\sum_{x,y\in\mathcal B}\phi(x-y),
\end{equation*}
which measures the distribution of the differences between elements of $\mathcal B$. The Fourier dual of the pair correlation is known as the \emph{form factor}
\begin{equation*}
\mathcal F(\mathcal B,\alpha)={1\over|\mathcal B|}\sum_{x,y\in\mathcal B}e^{2\pi i\alpha(x-y)}={1\over|\mathcal B|}\left|\sum_{x\in\mathcal B}e^{2\pi i\alpha x}\right|^2\qquad(\alpha\in\mathbb R),
\end{equation*}
so that, with $\widehat\phi(\alpha)=\int_{\mathbb R}\phi(x)e^{-2\pi i\alpha x}\mathrm d x$,
\begin{equation*}
\mathcal P(\mathcal B,\phi)=\int_{\mathbb R}\widehat\phi(\alpha)\mathcal F(\mathcal B,\alpha)\mathrm d\alpha.
\end{equation*}

Let $U(N)$ be the group of unitary $N\times N$ matrices. For $A\in U(N)$, denote by
\begin{equation*}
e^{i\theta_j(A)}\qquad 0\le\theta_j(A)<2\pi,\quad j=1,2,\dots,N
\end{equation*}
its eigenvalues. Then the mean gap between consecutive $\theta_j$ is $2\pi/N$. Setting $\mathcal B_A=\{N\theta_j/(2\pi)\}_{1\le j\le N}$, one has \cite[p. 113]{MehtaRandomMatrices1967} 
\begin{equation*}
\lim_{N\to\infty}\int_{U(N)}\mathcal P(\mathcal B_A,\phi)\mathrm d A=\phi(0)+\int_{\mathbb R}\phi(x)\left(1-\left({\sin\pi x\over\pi x}\right)^2\right)\mathrm d x
\end{equation*}
for every Schwartz $\phi:\mathbb R\to\mathbb C$, where $\mathrm d A$ is the Haar probability measure on $U(N)$. Equivalently, in the sense of distributions,
\begin{equation*}
\lim_{N\to\infty}\int_{U(N)}\mathcal F(\mathcal B_A,\alpha)\mathrm d A=\delta(\alpha)+\min(|\alpha|,1).
\end{equation*}
Following the shape of $\min(|\alpha|,1)$, we call $|\alpha|\le1$ the \emph{ramp range} and $|\alpha|\ge1$ the \emph{plateau range}. A sequence of sets $\mathcal B_n$ with $|\mathcal B_n|\to\infty$ is said to have \emph{CUE pair correlation} if $\mathcal P(\mathcal B_n,\phi)$ tends to the same limit as $n\to\infty$.

In 1973, Montgomery~\cite{MontgomeryPairCorrelation1973} showed, assuming RH, that the normalized zeros $\mathcal B_T=\{\gamma\log T/(2\pi):0<\gamma\le T\}$ of $\zeta(s)$ have CUE pair correlation as $T\to\infty$ for $\phi$ with $\operatorname{supp}\widehat\phi\subset(-1,1)$ and conjectured that this holds for every $\phi$. In 1996, Rudnick--Sarnak~\cite{RudnickSarnakZeros1996} extended this to the zeros of a primitive automorphic $L$-function and more generally to their $n$-level correlations, again for test functions with restricted Fourier support.

Pair correlation of zeros is closely related to the distribution of primes. In 1987, Goldston--Montgomery~\cite{GoldstonMontgomeryPairCorrelation1987} showed under RH that the CUE prediction for the form factor for zeros of $\zeta(s)$ is equivalent to the expected asymptotic formula for the variance of primes in short intervals. For families of Dirichlet $L$-functions, the analogous prime-side quantity is the variance of primes in arithmetic progressions. {\"O}zl{\"u}k (1996)~\cite{OzlukPairCorrelation1996} and Chandee--Lee--Liu--Radziwi{\l}{\l} (2014)~\cite{ChandeeLeeLiuRadziwill2014} related variances of Barban--Davenport--Halberstam type to form factors of families of Dirichlet $L$-functions. For a single modulus $q$, the author~\cite{LiuPairCorrelationHooley2026} recently established a connection between the form factor over primitive characters modulo $q$ and the variance of primes in residue classes modulo $q$ when $q$ is prime. Kandhil--Languasco--Moree (2026)~\cite{KLMPairCorrelation2026} showed that GRH and a version of the pair correlation conjecture for the zeros of $L(s,\chi)$ imply the Elliott--Halberstam conjecture.

We now return to the observation of Jiamin Li. Let $q_\chi$ be the conductor of $\chi^*$. By the explicit formula, the zeros $\frac12+i\gamma_{\chi^*}$ of $L(s,\chi^*)$ at bounded height have density $(\log q_\chi)/(2\pi)$, which is $\log N/(2\pi)$ on average. Thus, the mean spacing of the zeros in this family is $2\pi/\log N$, so inserting a parameter $\alpha$ into the left-hand side of \eqref{eq:li} gives the corresponding form factor
\begin{equation*}
K^-(\alpha,N)={2\over\varphi(N)}\sum_{\substack{\chi\bmod N\\ \chi(-1)=-1}}\left|\sum_{\gamma_{\chi^*}}{N^{i\alpha\gamma_{\chi^*}}\over\frac12+i\gamma_{\chi^*}}\right|^2\qquad(\alpha\in\mathbb R)
\end{equation*}
weighted by $(\frac12+i\gamma_{\chi^*})^{-1}$ and averaged over the odd characters modulo $N$. On the arithmetic side, $K^-(\alpha,N)$ corresponds to the \emph{congruence Goldbach sum}
\begin{equation*}
B^+(X,N)=\sum_{\substack{m,n\le X\\ m+n\equiv0\pmod N}}\Lambda(m)\Lambda(n)
\end{equation*}
with $X=N^\alpha$. Since $m+n=N$ is equivalent to $m+n\equiv0\pmod N$ for $m,n<N$, the case $\alpha=1$ recovers the Goldbach sum in \eqref{eq:goldbach-sharp}.

Instead of analyzing these objects directly, we study their smoothed versions. Working with smooth weights liberates us from worrying about convergence issues and truncation parameters once and for all. In this setting, we show that the form factor agrees with the CUE ramp for $|\alpha|\le1$. In the plateau range $1\le\alpha<2$, we formulate a conjectural expansion of the form factor that refines the CUE prediction, and we show that it implies a smoothed form of the Hardy--Littlewood conjecture for Goldbach sums and follows from the Hardy--Littlewood conjectures for sums and differences of primes. We focus on the odd family for definiteness, but our methods apply equally to the form factor over the even characters modulo $N$. See \autoref{subsec:even} for a detailed discussion.

\subsection{Smooth weights}\label{subsec:weights}

Over the integers, we replace sharp sums $\sum_{n\le X}a_n$ by smooth sums $\sum_na_nW(n/X)$ for some weight $W\in C_c^\infty((0,\infty))$. Let
\begin{equation*}
\widetilde W(s)=\int_0^\infty W(u)u^{s-1}\mathrm d u
\end{equation*}
be its Mellin transform. Over the zeros, the explicit formula carries $W$ to $\widetilde W(\rho)$, where $\rho$ runs over the nontrivial zeros. Under GRH, these lie on the critical line, $\rho=\frac12+i\gamma$ with $\gamma$ real, so the weight over the zeros is $f(\gamma)$, where $f(t)=\widetilde W(\frac12+it)$. For instance, for primitive $\chi$, the explicit formula relates
\begin{equation*}
\sum_n\Lambda(n)\chi(n)W\left({n\over X}\right)\quad\longleftrightarrow\quad-X^{1/2}\sum_{\gamma_{\chi^*}}f(\gamma_{\chi^*})X^{i\gamma_{\chi^*}}.
\end{equation*}

With $\widehat f(\xi)=\int_{\mathbb R}f(t)e^{-2\pi it\xi}\mathrm d t$, the formulas
\begin{equation}\label{eq:W-f}
f(t)=\widetilde W\left(\tfrac12+it\right),\qquad W(u)={u^{-1/2}\over2\pi}\widehat f\left({\log u\over2\pi}\right)
\end{equation}
give a bijective correspondence between $W\in C_c^\infty((0,\infty))$ and the \emph{band-limited} Schwartz functions $f$ on $\mathbb R$ (i.e. members of $\mathcal S(\mathbb R)$ whose Fourier transform has compact support). Thus either function determines the other, and whenever $f$ and $W$ occur together, they are related by these formulas. By the Paley--Wiener theorem~\cite[Theorem~7.3.1]{HormanderLinearPartialDifferentialI1990}, $f$ extends to an entire function, which is available for explicit formulas. Plancherel gives the identities
\begin{equation}\label{eq:plancherel}
\int_0^\infty|W(u)|^2\mathrm d u={1\over2\pi}\int_{\mathbb R}|f(t)|^2\mathrm d t,\qquad\int_0^\infty|W(u)|^2\log u\mathrm d u={1\over2\pi i}\int_{\mathbb R}f'(t)\overline{f(t)}\mathrm d t.
\end{equation}
Also $\int_0^\infty W(u)\mathrm d u=f(-\frac i2)$, and we write $\|W\|_{L^2}^2=\int_0^\infty|W(u)|^2\mathrm d u$.

\subsection{The form factors \texorpdfstring{$K_f^\pm(\alpha,N)$}{K\_f(alpha,N)}}\label{subsec:form-factors}

Let $N>2$. For a Dirichlet character $\chi$ modulo $N$, write $\chi^*$ for the primitive character inducing $\chi$ and $q_\chi$ for its conductor, and write $\chi_0$ for the principal character modulo $N$. Write the nontrivial zeros of $L(s,\chi^*)$ as $\rho=\frac12+i\gamma_{\chi^*}$, counted with multiplicity. GRH for Dirichlet $L$-functions is assumed throughout, so that the $\gamma_{\chi^*}$ are real. For a function $a$ on the characters modulo $N$, the averages over the even and the odd families are
\begin{equation*}
\left\langle a(\chi)\right\rangle_N^+={2\over\varphi(N)}\sum_{\substack{\chi\bmod N\\ \chi(-1)=1\\ \chi\ne\chi_0}}a(\chi),\qquad\left\langle a(\chi)\right\rangle_N^-={2\over\varphi(N)}\sum_{\substack{\chi\bmod N\\ \chi(-1)=-1}}a(\chi).
\end{equation*}
We also write
\begin{equation*}
\left\langle a(\chi)\right\rangle_N={1\over\varphi(N)}\sum_{\substack{\chi\bmod N\\ \chi\ne\chi_0}}a(\chi)=\frac12\left(\left\langle a(\chi)\right\rangle_N^++\left\langle a(\chi)\right\rangle_N^-\right)
\end{equation*}
for the average over all nonprincipal characters.
Superscripts $+$ and $-$ denote the even and the odd family respectively, and in statements covering both families, $\langle\cdot\rangle_N^\pm$ goes with the upper and lower signs respectively. The exclusion of $\chi_0$ matters only in the even family. The same notation is used for characters modulo any $q>2$: $\chi^*$ and $q_\chi$ are defined as above, $\chi_0$ is the principal character modulo $N$ unless another modulus is indicated, and $\langle\cdot\rangle_q^\pm$ and $\langle\cdot\rangle_q$ are defined as above with $q$ in place of $N$. A starred sum $\sideset{}{^*}\sum_{\chi\bmod q}$ runs over the primitive characters modulo $q$.

The unnormalized \emph{even} and \emph{odd form factors} are
\begin{equation*}
K_f^\pm(\alpha,N)=\left\langle\left|\sum_{\gamma_{\chi^*}}f(\gamma_{\chi^*})N^{i\alpha\gamma_{\chi^*}}\right|^2\right\rangle_N^\pm,
\end{equation*}
where the square pairs zeros of the same $L(s,\chi^*)$, and the weight $f$ is evaluated at $\gamma_{\chi^*}$ itself rather than at the normalized ordinate $\gamma_{\chi^*}\log N/(2\pi)$. Since $f$ decays rapidly, this reflects that $K_f^\pm$ is a statistic of zeros of bounded height. By the explicit formula, the weighted number of these zeros is
\begin{equation}\label{eq:N-def}
\left\langle\sum_{\gamma_{\chi^*}}|f(\gamma_{\chi^*})|^2\right\rangle_N^\pm=\mathcal N_f(N)+o(\log N),\qquad\mathcal N_f(N)={\log N\over2\pi}\int_{\mathbb R}|f(t)|^2\mathrm d t,
\end{equation}
so the analogs of $\mathcal F(\mathcal B,\alpha)$, which carries the factor $1/|\mathcal B|$, are $K_f^\pm(\alpha,N)/\mathcal N_f(N)$.

The form factor $K^-(\alpha,N)$ of the introduction is the formal case $f(t)=(\frac12+it)^{-1}$ of $K_f^-(\alpha,N)$, which comes from the sharp cutoff $W=\mathbf 1_{[0,1]}$.

Throughout, $\varepsilon$ denotes an arbitrarily small positive number, and implied constants in $O$ and $\ll$ may depend on $W$ (equivalently $f$) and on $\varepsilon$. A range such as $X\gg N$ means $X\ge cN$ for an arbitrary fixed $c>0$, and implied constants may then depend also on $c$.

\subsection{Main results}\label{subsec:main-results}

For $W\in C_c^\infty((0,\infty))$, $X>0$, and $h\in\mathbb Z$, put
\begin{equation*}
R_W^+(X,h)=\sum_{\substack{m,n\ge1\\ m+n=h}}\Lambda(m)\Lambda(n)W\left({m\over X}\right)\overline{W\left({n\over X}\right)},\qquad(W*\overline W)(y)=\int_0^yW(u)\overline{W(y-u)}\mathrm d u,
\end{equation*}
\begin{equation*}
R_W^-(X,h)=\sum_{\substack{m,n\ge1\\ m-n=h}}\Lambda(m)\Lambda(n)W\left({m\over X}\right)\overline{W\left({n\over X}\right)},\qquad J_W(y)=\int_0^\infty W(u+y)\overline{W(u)}\mathrm d u.
\end{equation*}

\begin{hypothesis}[$\mathrm{HL}^+$]\phantomsection\label{hyp:HLplus}
For every $W\in C_c^\infty((0,\infty))$, uniformly for integers $h>0$ as $X\to\infty$,
\begin{equation}\label{eq:sum-HL}
R_W^+(X,h)=X\mathfrak S(h)(W*\overline W)\left({h\over X}\right)+O\left(X^{1/2+\varepsilon}\right).
\end{equation}
\end{hypothesis}

\begin{hypothesis}[$\mathrm{HL}^-$]\phantomsection\label{hyp:HLminus}
For every $W\in C_c^\infty((0,\infty))$, uniformly for integers $h>0$ as $X\to\infty$,
\begin{equation*}
R_W^-(X,h)=X\mathfrak S(h)J_W\left({h\over X}\right)+O\left(X^{1/2+\varepsilon}\right).
\end{equation*}
\end{hypothesis}

The statements \HLplus{} and \HLminus{} are smoothed versions of the conjectures of Hardy--Littlewood~\cite{HardyLittlewoodPartitioIII1923} for sums and differences of two primes.

First, we show that the leading term of $K_f^-$ is consistent with the CUE prediction.
\begin{theorem}\label{thm:A}
Put
\begin{equation}\label{eq:spike}
S_f^-(\alpha,N)={\left\langle(\log q_\chi)^2\right\rangle_N^-\over4\pi^2}\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|^2\qquad(\alpha\in\mathbb R).
\end{equation}
Then uniformly for $\alpha\in[-1,1]$,
\begin{equation}\label{eq:FF-small}
\begin{aligned}
K_f^-(\alpha,N)&=S_f^-(\alpha,N)+\min(|\alpha|,1)\mathcal N_f(N)\\
&\quad+O\left(\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|+(\log\log 3N)^3\right).
\end{aligned}
\end{equation}
If in addition \HLplus{} and \HLminus{} hold, then the same expansion holds locally uniformly for $\alpha\in(-2,2)$.
\end{theorem}

\begin{corollary}[Pair correlation]\label{cor:pair-correlation}
Let $f\ne0$. Then, in the sense of distributions on $[-1,1]$,
\begin{equation}\label{eq:FF-distribution}
\lim_{N\to\infty}{K_f^-(\alpha,N)\over\mathcal N_f(N)}=\delta(\alpha)+\min(|\alpha|,1).
\end{equation}
Moreover, for every $\phi\in L^1(\mathbb R)$ with $\operatorname{supp}\widehat\phi\subset[-1,1]$,
\begin{equation}\label{eq:pair-correlation}
\begin{aligned}
&\lim_{N\to\infty}{1\over\mathcal N_f(N)}\left\langle\sum_{\gamma_{\chi^*},\gamma'_{\chi^*}}f(\gamma_{\chi^*})\overline{f(\gamma'_{\chi^*})}\phi\left({(\gamma_{\chi^*}-\gamma'_{\chi^*})\log N\over2\pi}\right)\right\rangle_N^-\\
&\qquad=\phi(0)+\int_{\mathbb R}\phi(x)\left(1-\left({\sin\pi x\over\pi x}\right)^2\right)\mathrm d x.
\end{aligned}
\end{equation}
Under \HLplus{} and \HLminus, the conclusions above continue to hold with both occurrences of $[-1,1]$ replaced by $(-2,2)$.
\end{corollary}

\begin{remark}
Montgomery~\cite{MontgomeryPairCorrelation1973} proved the analogous asymptotic for the zeros of $\zeta(s)$ locally uniformly on $(-1,1)$. The extension to the closed interval $[-1,1]$ in \autoref{thm:A} is made possible by an upper-bound sieve. This is similar to what happened in Hughes--Rudnick~\cite{HughesRudnickLinearStatistics2003}, where they applied a sieve to reach the endpoint of the admissible support for test functions when studying low-lying zeros of Dirichlet $L$-functions.
\end{remark}

We now present the zero statistic that we relate to the Goldbach conjecture: an expansion of $K_f^-$ in the plateau range $1\le\alpha<2$ that refines the CUE prediction beyond its leading term.

\begin{hypothesis}[$\mathrm{FF}^-$]\phantomsection\label{hyp:FFminus}
For every $W\in C_c^\infty((0,\infty))$, locally uniformly for $\alpha\in[1,2)$ as $N\to\infty$,
\begin{equation}\label{eq:FF-H}
K_f^-(\alpha,N)=\alpha\mathcal N_f(N)+{1\over2\pi i}\int_{\mathbb R}f'(t)\overline{f(t)}\mathrm d t+\mathcal H_W(N^\alpha,N)+O\left(N^{\alpha/2-1+\varepsilon}\right),
\end{equation}
where $\mathcal H_W$ is the finite sum
\begin{equation}\label{eq:H-def}
\mathcal H_W(X,N)=\sum_{k\ge1}\mathfrak S(kN)\left(2\operatorname{Re}J_W\left({kN\over X}\right)-(W*\overline W)\left({kN\over X}\right)\right).
\end{equation}
\end{hypothesis}

\FFminus{} is consistent with the CUE prediction. It follows from \autoref{lem:H-evaluated} that locally uniformly for $\alpha\in[1,2)$,
\begin{equation*}
\mathcal H_W(N^\alpha,N)=-(\alpha-1)\mathcal N_f(N)+O\left((\log\log 3N)^3\right),
\end{equation*}
so \eqref{eq:FF-H} gives $K_f^-(\alpha,N)\sim\mathcal N_f(N)$. More precisely, one has 
\begin{equation*}
\begin{aligned}
K_f^-(\alpha,N)&={1\over2\pi}\left(\log N-\gamma_0-\log2\pi-\sum_{p\mid N}{\log p\over p-1}\right)\int_{\mathbb R}|f(t)|^2\mathrm d t+{1\over2\pi i}\int_{\mathbb R}f'(t)\overline{f(t)}\mathrm d t\\
&\quad+\operatorname{Re}\int_0^\infty(\log t)J_W'(t)\mathrm d t-\frac12\int_0^\infty(\log t)(W*\overline W)'(t)\mathrm d t\\
&\quad+O\left(N^{-(\alpha-1)/2+\varepsilon}+N^{\alpha/2-1+\varepsilon}\right),
\end{aligned}
\end{equation*}
for $1<\alpha<2$, where $\gamma_0$ is Euler's constant. We keep $\mathcal H_W$ unevaluated in \FFminus{} because the error $N^{-(\alpha-1)/2+\varepsilon}$ is not $o(1)$ as $\alpha\to1^+$.

\begin{theorem}\label{thm:B}
\HLplus{} is equivalent to
\begin{equation}\label{eq:FF-H-edge}
K_f^-(1,N)=\mathcal N_f(N)+{1\over2\pi i}\int_{\mathbb R}f'(t)\overline{f(t)}\mathrm d t+\mathcal H_W(N,N)+O\left(N^{-1/2+\varepsilon}\right)
\end{equation}
for every $W\in C_c^\infty((0,1))$. In particular, \FFminus{} implies \HLplus.
\end{theorem}

\begin{theorem}\label{thm:C}
Under \HLminus{}, \HLplus{} is equivalent to \FFminus{}.
\end{theorem}

\begin{remark}
\HLminus{} is stronger than needed: As we will see in \autoref{subsec:proofs-main}, every result above that assumes \HLminus{} holds with \HLminus{} replaced by the weaker hypothesis \FG{} introduced in \autoref{subsec:strategy}.
\end{remark}

Our method also applies beyond the Goldbach problem. In \autoref{subsec:hooley-composite}, we extend the equivalence~\cite[Theorem~3]{LiuPairCorrelationHooley2026} between Hooley's conjecture and the CUE prediction of the form factor over all nonprincipal characters from prime to composite moduli.

\subsection{Strategy of proof}\label{subsec:strategy}
The smoothed congruence Goldbach sum is
\begin{equation*}
B_W^+(X,N)=\sum_{\substack{m,n\ge1\\ m+n\equiv0\pmod N}}\Lambda(m)\Lambda(n)W\left({m\over X}\right)\overline{W\left({n\over X}\right)}=\sum_{k\ge1}R_W^+(X,kN).
\end{equation*}
The sharp cutoff form of \HLplus{} is equivalent to the expected asymptotic for $B_W^+(X,N)$ with $W=\mathbf 1_{[0,1]}$, and this equivalence remains true after smoothing:

\begin{proposition}[Congruence Goldbach and $(\mathrm{HL}^+)$]\label{prop:congruence-goldbach}
Unconditionally, the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item \HLplus.
\item For every $W\in C_c^\infty((0,\infty))$, uniformly for $1\le X\le N^2$ as $N\to\infty$,
\begin{equation}\label{eq:congruence-HL}
B_W^+(X,N)=X\sum_{k\ge1}\mathfrak S(kN)(W*\overline W)\left({kN\over X}\right)+O\left(X^{3/2}N^{-1+\varepsilon}\right).
\end{equation}
\item For every $W\in C_c^\infty((0,1))$, as $N\to\infty$,
\begin{equation}\label{eq:weighted-Goldbach}
R_W^+(N,N)=N\mathfrak S(N)(W*\overline W)(1)+O\left(N^{1/2+\varepsilon}\right).
\end{equation}
\end{enumerate}
\end{proposition}

Replacing the equation $m+n=N$ by the congruence $m+n\equiv0\pmod N$ allows us to study the problem using Dirichlet characters. For a character modulo $N$, define
\begin{equation*}
\psi_W(X,\chi)=\sum_{n\ge1}\Lambda(n)\chi(n)W\left({n\over X}\right).
\end{equation*}
Then, by character orthogonality, one has
\begin{align*}
B_W^+(X,N)
&\approx{1\over\varphi(N)}\sum_{\chi\bmod N}\chi(-1)|\psi_W(X,\chi)|^2 \\
&={1\over\varphi(N)}\sum_{\chi\bmod N}|\psi_W(X,\chi)|^2-\langle|\psi_W(X,\chi)|^2\rangle_N^-.
\end{align*}
Isolating the principal character term and using $\psi_W(X,\chi_0)\approx X\int_0^\infty W(u)\mathrm d u$,
\begin{equation*}
B_W^+(X,N)\approx{X^2\over\varphi(N)}\left|\int_0^\infty W(u)\mathrm d u\right|^2+G_W(X,N)-\left\langle|\psi_W(X,\chi)|^2\right\rangle_N^-.
\end{equation*}
Here, $G_W$ measures the variance of the error term of the prime number theorem in arithmetic progressions:
\begin{equation}\label{eq:G-characters}
\begin{aligned}
G_W(X,N)&=\left\langle|\psi_W(X,\chi)|^2\right\rangle_N\\
&=\sum_{\substack{r\bmod N\\ (r,N)=1}}\left|\sum_{(n,N)=1}\left(\mathbf 1_{n\equiv r\,(N)}-{1\over\varphi(N)}\right)\Lambda(n)W\left({n\over X}\right)\right|^2.
\end{aligned}
\end{equation}
By the explicit formula, at $X=N^\alpha$, the odd family average becomes the odd form factor, and
\begin{equation*}
K_f^-(\alpha,N)\approx S_f^-(\alpha,N)+{G_W(N^\alpha,N)-B_W^+(N^\alpha,N)\over N^\alpha}+{N^\alpha\over\varphi(N)}\left|\int_0^\infty W(u)\mathrm d u\right|^2.
\end{equation*}
The variance $G_W$ was studied by Hooley~\cite{HooleySequences1975}, who conjectured, under unspecified conditions, that $G_W(X,N)\sim\|W\|_{L^2}^2X\log N$.\footnote{Hooley stated the conjecture for the sharp cutoff, as $G(X,N)\sim X\log N$ for the variance $G(X,N)$ displayed below. The asymptotic above is its form for the smooth weight $W$.} See~\cite{KeatingRudnickVariance2014,LiuPairCorrelationHooley2026} for a history of this conjecture. For prime moduli, it is equivalent to the CUE prediction of the form factor of the primitive characters modulo $N$ in the plateau range~\cite[Theorem~3]{LiuPairCorrelationHooley2026}.

In the sharp-cutoff setting, with
\begin{equation*}
G(X,N)=\sum_{(r,N)=1}\left(\psi(X;N,r)-{X\over\varphi(N)}\right)^2,\qquad\psi(X;N,r)=\sum_{\substack{n\le X\\ n\equiv r\pmod N}}\Lambda(n),
\end{equation*}
Friedlander--Goldston~\cite{FriedlanderGoldstonVariance1996} conjectured that, uniformly for $X^{1/2+\varepsilon}\le N\le X^{1-\varepsilon}$,
\begin{equation}\label{eq:FG-sharp}
G(X,N)=X\log N-X\left(\gamma_0+\log2\pi+\sum_{p\mid N}{\log p\over p-1}\right)+O\left(X^{1-\delta(\varepsilon)}\right),
\end{equation}
and proved it using RH and the sharp-cutoff form of \HLminus. We develop their work in the smooth setting, where it leads to the following hypothesis.

\begin{hypothesis}[$\mathrm{FG}$]\phantomsection\label{hyp:FG}
For every $W\in C_c^\infty((0,\infty))$, uniformly for $X^{1/2}\le N\ll X$ as $N\to\infty$,
\begin{equation}\label{eq:FG-variance}
\begin{aligned}
G_W(X,N)&=X\log X\|W\|_{L^2}^2+X\int_0^\infty|W(u)|^2\log u\mathrm d u\\
&\quad+2X\sum_{k\ge1}\mathfrak S(kN)\operatorname{Re}J_W\left({kN\over X}\right)-{X^2\over\varphi(N)}\left|\int_0^\infty W(u)\mathrm d u\right|^2\\
&\quad+O\left(X^{3/2}N^{-1+\varepsilon}\right).
\end{aligned}
\end{equation}
\end{hypothesis}

\begin{remark}\label{rem:FG-evaluated}
Put
\begin{equation}\label{eq:T-def}
T_W=\operatorname{Re}\int_0^\infty(\log t)J_W'(t)\mathrm d t,\qquad M_W=\int_0^\infty|W(u)|^2\log u\mathrm d u={1\over2\pi i}\int_{\mathbb R}f'(t)\overline{f(t)}\mathrm d t,
\end{equation}
the last identity by \eqref{eq:plancherel}. Let $\delta>0$ and $X^{1/2+\delta}\le N\le X^{1-\delta}$. Evaluating the singular-series sum in \eqref{eq:FG-variance} by (a) of \autoref{lem:SS-W} cancels the main term and turns \FG{} into
\begin{equation*}
\begin{aligned}
G_W(X,N)&=X\log N\|W\|_{L^2}^2-X\left(\gamma_0+\log2\pi+\sum_{p\mid N}{\log p\over p-1}\right)\|W\|_{L^2}^2\\
&\quad+X(M_W+T_W)+O\left(X^{1/2+\varepsilon}N^{1/2}+X^{3/2}N^{-1+\varepsilon}\right)
\end{aligned}
\end{equation*}
for every $\varepsilon>0$. Choosing $\varepsilon$ small in terms of $\delta$ turns the error into a power saving. In particular, \FG{} implies the smoothed Hooley conjecture $G_W(X,N)\sim\|W\|_{L^2}^2X\log N$ in this range. One can check $M_W+T_W=0$ when $W=\mathbf 1_{[0,1]}$, so this is consistent with the sharp-cutoff refinement \eqref{eq:FG-sharp}.
\end{remark}

As in the sharp cutoff setting, one has

\begin{proposition}[Friedlander--Goldston]\label{prop:HL-FG}
\HLminus{} implies \FG.
\end{proposition}

Inserting \FG{} and \eqref{eq:congruence-HL} into this heuristic gives \eqref{eq:FF-H}, and the main propositions in \autoref{sec:main-propositions} make this precise.

\subsection{Organization of the paper}\label{subsec:organization}

In \autoref{sec:main-propositions}, we state the main propositions: the evaluation of $K_f^-$ in the ramp range and its expansion in the plateau range in terms of $B_W^+$, from which we deduce the main theorems. In \autoref{sec:preliminaries}, we collect the technical lemmas needed by the proofs. In \autoref{sec:proofs}, we prove the propositions, and in \autoref{sec:further}, we explain how the results transfer to the even form factor and extend the equivalence between Hooley's conjecture and the CUE prediction of the form factor to composite moduli.

%\section*{Acknowledgments}

\section*{AI disclosure}

Claude Opus 5.5 was used to assist with checking mathematical derivations and revising the exposition. The mathematical ideas originate from the human author.

\section{Main propositions}\label{sec:main-propositions}

\subsection{Ramp range}\label{subsec:ramp}

We evaluate the odd form factor $K_f^-(\alpha,N)$ in $|\alpha|\le 1$. In particular, we obtain an expansion with power saving error in $|\alpha|<1$ and a leading term asymptotic valid uniformly throughout $|\alpha|\le 1$. The following lemma shows that it suffices to consider $\alpha\ge0$.

\begin{lemma}\label{lem:reflection}
Put $f_-(t)=f(-t)$. Then $f_-$ corresponds to the weight $W_-(u)=u^{-1}W(1/u)\in C_c^\infty((0,\infty))$, and
\begin{equation*}
\mathcal N_{f_-}(N)=\mathcal N_f(N),\qquad S_{f_-}^-(\alpha,N)=S_f^-(-\alpha,N)\qquad(\alpha\in\mathbb R).
\end{equation*}
Moreover, for every real $\alpha$,
\begin{equation*}
K_f^-(-\alpha,N)=K_{f_-}^-(\alpha,N).
\end{equation*}
\end{lemma}

\begin{proposition}\label{prop:ramp}
\begin{enumerate}[label=(\alph*)]
\item Locally uniformly for $\alpha\in[0,1)$,
\begin{equation}\label{eq:FF-ramp-proved}
\begin{aligned}
K_f^-(\alpha,N)&=S_f^-(\alpha,N)+\alpha\mathcal N_f(N)+M_W\\
&\quad+O\left(\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|+\min\left(\log\log 3N,N^{\varepsilon-\alpha/2}\right)\right).
\end{aligned}
\end{equation}
\item Uniformly for $\alpha\in[0,1]$,
\begin{equation}\label{eq:FF-leading}
\begin{aligned}
K_f^-(\alpha,N)&=S_f^-(\alpha,N)+\alpha\mathcal N_f(N)\\
&\quad+O\left(\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|+\log\log 3N\right).
\end{aligned}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{lemma}\label{lem:S-size}
Uniformly for real $\alpha$,
\begin{equation*}
S_f^-(\alpha,N)=\left(1+O\left({\log\log 3N\over\log N}\right)\right){(\log N)^2\over4\pi^2}\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|^2.
\end{equation*}
The same holds for $S_f(\alpha,N)$, defined by \eqref{eq:spike} with $\langle\cdot\rangle_N$ in place of $\langle\cdot\rangle_N^-$.
\end{lemma}

\subsection{Plateau range}\label{subsec:plateau}

Now, we study $K_f^-$ in the range $|\alpha|\ge 1$ in which it is expected to be a plateau. In this range, both $G_W$ and $B_W^+$ contribute to $K_f^-$. We expand $K_f^-$ in terms of the congruence Goldbach sum $B_W^+$, which relates \FFminus{} to \HLplus, and evaluate the singular-series sum $\mathcal H_W$ that \FFminus{} predicts for these contributions.

We begin with the expansion in terms of $B_W^+$.

\begin{proposition}\label{prop:odd-plateau}
Assume \FG. Then, locally uniformly for $\alpha\in[1,2)$,
\begin{equation}\label{eq:odd-plateau}
\begin{aligned}
K_f^-(\alpha,N)&=\alpha\mathcal N_f(N)+M_W+2\sum_{k\ge1}\mathfrak S(kN)\operatorname{Re}J_W\left({kN\over N^\alpha}\right)\\
&\quad-{B_W^+(N^\alpha,N)\over N^\alpha}+O\left(N^{\alpha/2-1+\varepsilon}\right).
\end{aligned}
\end{equation}
\end{proposition}

\begin{remark}\label{rem:negative-alpha}
By \autoref{lem:reflection}, one can obtain a similar expansion of $K_f^-(\alpha,N)$ for $\alpha\in(-2,-1]$.
\end{remark}

\begin{corollary}\label{cor:FF-HL}
Assume \FG. Then \FFminus{} holds if and only if \HLplus{} holds.
\end{corollary}

When $\operatorname{supp}W\subset(0,1)$ and $\alpha=1$, neither \HLminus{} nor \FG{} is needed.

\begin{proposition}[Goldbach sum and the odd form factor]\label{prop:goldbach-FF}
Let $W\in C_c^\infty((0,1))$. For every $N$,
\begin{equation}\label{eq:Goldbach-FF}
K_f^-(1,N)=\mathcal N_f(N)+M_W-{R_W^+(N,N)\over N}+O\left(N^{-1/2+\varepsilon}\right).
\end{equation}
\end{proposition}

We next evaluate the singular-series sum $\mathcal H_W$ in \eqref{eq:H-def}. Put
\begin{equation}\label{eq:U-def}
U_W=\frac12\int_0^\infty(\log t)(W*\overline W)'(t)\mathrm d t.
\end{equation}

\begin{lemma}\label{lem:H-evaluated}
Unconditionally, locally uniformly for $\alpha\in[1,2)$,
\begin{equation*}
\begin{aligned}
\mathcal H_W(N^\alpha,N)&=-\left((\alpha-1)\log N+\gamma_0+\log2\pi+\sum_{p\mid N}{\log p\over p-1}\right)\|W\|_{L^2}^2\\
&\quad+T_W-U_W+O\left(\min\left(N^{-(\alpha-1)/2+\varepsilon},(\log\log 3N)^3\right)\right).
\end{aligned}
\end{equation*}
In particular, locally uniformly for $\alpha\in[1,2)$,
\begin{equation*}
\mathcal H_W(N^\alpha,N)=-(\alpha-1)\mathcal N_f(N)+O\left((\log\log 3N)^3\right).
\end{equation*}
\end{lemma}

\subsection{Deduction of the main theorems}\label{subsec:proofs-main}

\begin{proof}[Proof of \autoref{thm:A}]
By \autoref{lem:reflection}, it suffices to prove \eqref{eq:FF-small} for $\alpha\ge0$.

For $0\le\alpha\le1$, we have $\min(\alpha,1)=\alpha$, so the first conclusion follows from (b) of \autoref{prop:ramp}.

Under \HLplus{} and \HLminus, \autoref{prop:HL-FG}, \autoref{cor:FF-HL}, and \autoref{lem:H-evaluated} give
\begin{equation*}
K_f^-(\alpha,N)=\mathcal N_f(N)+O\left((\log\log 3N)^3\right)\qquad(\alpha\in[1,2)).
\end{equation*}
Since $S_f^-(\alpha,N)$ and $\widehat f(-{\alpha\log N\over2\pi})$ vanish for $\alpha\ge1$ and large $N$, this is the second conclusion.
\end{proof}

\begin{proof}[Proof of \autoref{cor:pair-correlation}]
Let $\widehat\phi$ be continuous with compact support. By \autoref{lem:S-size} and \eqref{eq:N-def},
\begin{equation*}
\begin{aligned}
\int_{\mathbb R}\widehat\phi(\alpha){S_f^-(\alpha,N)\over\mathcal N_f(N)}\mathrm d\alpha&=(1+o(1)){(\log N)^2\over4\pi^2\mathcal N_f(N)}\int_{\mathbb R}\widehat\phi(\alpha)\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|^2\mathrm d\alpha\\
&=(1+o(1)){\log N\over2\pi\mathcal N_f(N)}\int_{\mathbb R}\widehat\phi\left(-{2\pi\xi\over\log N}\right)|\widehat f(\xi)|^2\mathrm d\xi\qquad\left(\xi=-{\alpha\log N\over2\pi}\right)\\
&=(1+o(1)){\int_{\mathbb R}\widehat\phi(-2\pi\xi/\log N)|\widehat f(\xi)|^2\mathrm d\xi\over\int_{\mathbb R}|f(t)|^2\mathrm d t}\\
&\to\widehat\phi(0){\int_{\mathbb R}|\widehat f(\xi)|^2\mathrm d\xi\over\int_{\mathbb R}|f(t)|^2\mathrm d t}=\widehat\phi(0),
\end{aligned}
\end{equation*}
so $S_f^-(\alpha,N)/\mathcal N_f(N)\to\delta(\alpha)$ in the distributional sense. Hence \autoref{thm:A} gives
\begin{equation*}
\lim_{N\to\infty}{K_f^-(\alpha,N)\over\mathcal N_f(N)}=\delta(\alpha)+\min(|\alpha|,1)
\end{equation*}
in the sense of distributions on $[-1,1]$, or on $(-2,2)$ under \HLplus{} and \HLminus. This is \eqref{eq:FF-distribution}, and \eqref{eq:pair-correlation} is its Fourier dual.
\end{proof}

\begin{proof}[Proof of \autoref{thm:B}]
Let $W\in C_c^\infty((0,1))$. Since $\operatorname{supp}W\subset(0,1)$, we have $J_W(y)=0$ for $y\ge1$ and $(W*\overline W)(y)=0$ for $y\ge2$. Hence
\begin{equation*}
\mathcal H_W(N,N)=-\mathfrak S(N)(W*\overline W)(1),
\end{equation*}
and by \autoref{prop:goldbach-FF}, \eqref{eq:FF-H-edge} is equivalent to
\begin{equation*}
{R_W^+(N,N)\over N}=\mathfrak S(N)(W*\overline W)(1)+O\left(N^{-1/2+\varepsilon}\right),
\end{equation*}
which is the asymptotic in (iii) of \autoref{prop:congruence-goldbach}. Since (iii) is equivalent to \HLplus{} by that proposition, \eqref{eq:FF-H-edge} for every $W\in C_c^\infty((0,1))$ is equivalent to \HLplus. The second part follows because \eqref{eq:FF-H-edge} is the case $\alpha=1$ of \FFminus.
\end{proof}

\begin{proof}[Proof of \autoref{thm:C}]
Combine \autoref{prop:HL-FG} and \autoref{cor:FF-HL}.
\end{proof}

\section{Technical preliminaries}\label{sec:preliminaries}

\subsection{The explicit formula}\label{subsec:explicit-formula}

We use the explicit formula in the following form. For a proof, see~\cite[Proposition~2.1]{RudnickSarnakZeros1996}.
\begin{lemma}[Explicit formula]\label{lem:EF}
Let $\chi$ be a primitive nonprincipal character of conductor $q$, and put
\begin{equation*}
\kappa={1-\chi(-1)\over2},\qquad G_\kappa(s)=\frac12{\Gamma'\over\Gamma}\left({s+\kappa\over2}\right)+\frac12{\Gamma'\over\Gamma}\left({1+\kappa-s\over2}\right)-\log\pi.
\end{equation*}
For every band-limited Schwartz function $h$,
\begin{equation*}
\begin{aligned}
\sum_{\gamma_\chi}h\left({\gamma_\chi\over2\pi}\right)&=\widehat h(0)\log q-\sum_{n\ge1}{\Lambda(n)\over\sqrt n}\left[\chi(n)\widehat h(\log n)+\overline\chi(n)\widehat h(-\log n)\right]\\
&\quad+\int_{\mathbb R}h(u)G_\kappa\left(\tfrac12+2\pi iu\right)\mathrm d u.
\end{aligned}
\end{equation*}
\end{lemma}

$G_\kappa$ is a meromorphic function whose poles are at $s=-\kappa-2m$ and $s=1+\kappa+2m$, $m\ge0$, and $G_\kappa(s)\ll\log(2+|s|)$ in vertical strips away from these poles.

\begin{lemma}\label{lem:gamma-bound}
Unconditionally and uniformly for $X\ge1$ and $\kappa\in\{0,1\}$,
\begin{equation*}
\mathcal G_\kappa(X):={1\over2\pi}\int_{\mathbb R}X^{it}f(t)G_\kappa\left(\tfrac12+it\right)\mathrm d t\ll X^{-\frac12}.
\end{equation*}
\end{lemma}

\begin{proof}
With $s=\frac12+it$,
\begin{equation*}
\begin{aligned}
\mathcal G_\kappa(X)&={1\over2\pi i}\int_{(\frac12)}X^{s-\frac12}\widetilde W(s)G_\kappa(s)\mathrm d s\\
&=\operatorname*{Res}_{s=-\kappa}X^{s-\frac12}\widetilde W(s)G_\kappa(s)+{1\over2\pi i}\int_{(-1-\kappa)}X^{s-\frac12}\widetilde W(s)G_\kappa(s)\mathrm d s.
\end{aligned}
\end{equation*}
As ${\Gamma'\over \Gamma}(z)=-z^{-1}+O(1)$ near $z=0$,
\begin{equation*}
\begin{aligned}
\operatorname*{Res}_{s=-\kappa}X^{s-\frac12}\widetilde W(s)G_\kappa(s)&=X^{-\frac12-\kappa}\widetilde W(-\kappa)\cdot\frac12\cdot(-2)\\
&=-X^{-\frac12-\kappa}\int_0^\infty W(u)u^{-1-\kappa}\mathrm d u.
\end{aligned}
\end{equation*}
By the rapid decay of $\widetilde W$ in vertical strips, the shifted integral is $O(X^{-\frac32-\kappa})$, so
\begin{equation*}
\mathcal G_\kappa(X)=-X^{-\frac12-\kappa}\int_0^\infty W(u)u^{-1-\kappa}\mathrm d u+O\left(X^{-\frac32-\kappa}\right)\ll X^{-\frac12}.\qedhere
\end{equation*}
\end{proof}

\begin{lemma}\label{lem:EF-W}
For $\chi$ primitive of conductor $q>2$, uniformly for $X\ge1$,
\begin{equation*}
\sum_{\gamma_\chi}X^{i\gamma_\chi}f(\gamma_\chi)=X^{-\frac12}W(1/X)\log q-X^{-\frac12}\psi_W(X,\chi)+O\left(X^{-\frac12}\right).
\end{equation*}
\end{lemma}

\begin{proof}
Apply \autoref{lem:EF} with
\begin{equation*}
h_X(u)=X^{2\pi iu}f(2\pi u),\qquad\widehat h_X(v)=X^{-\frac12}e^{v/2}W\left({e^v\over X}\right).
\end{equation*}
Then $h_X(\gamma_\chi/2\pi)=X^{i\gamma_\chi}f(\gamma_\chi)$, and
\begin{equation*}
{\Lambda(n)\over\sqrt n}\widehat h_X(\log n)=X^{-\frac12}\Lambda(n)W\left({n\over X}\right),
\end{equation*}
\begin{equation*}
{\Lambda(n)\over\sqrt n}\widehat h_X(-\log n)=X^{-\frac12}{\Lambda(n)\over n}W\left({1\over nX}\right),
\end{equation*}
\begin{equation*}
\int_{\mathbb R}h_X(u)G_\kappa\left(\tfrac12+2\pi iu\right)\mathrm d u=\mathcal G_\kappa(X),
\end{equation*}
so that
\begin{equation*}
\begin{aligned}
\sum_{\gamma_\chi}X^{i\gamma_\chi}f(\gamma_\chi)&=X^{-\frac12}W(1/X)\log q-X^{-\frac12}\psi_W(X,\chi)\\
&\quad-X^{-\frac12}\sum_{n\ge1}{\Lambda(n)\over n}\overline\chi(n)W\left({1\over nX}\right)+\mathcal G_\kappa(X).
\end{aligned}
\end{equation*}
Since $X\ge1$, only $n\ll1$ contribute, so
\begin{equation*}
X^{-\frac12}\sum_{n\ge1}{\Lambda(n)\over n}\left|W\left({1\over nX}\right)\right|\ll X^{-\frac12},
\end{equation*}
and $\mathcal G_\kappa(X)\ll X^{-1/2}$ by \autoref{lem:gamma-bound}.
\end{proof}

\subsection{Primitive characters and their conductors}\label{subsec:conductors}

In this section, $\chi$ is a character modulo $q>2$, and $q_\chi$ is the conductor of $\chi^*$. Everything here is unconditional.

\begin{lemma}\label{lem:mertens-q}
For $k=1,2$ and $Y\ge2$,
\begin{equation*}
\sum_{\substack{p\mid q\\ p\le Y}}{(\log p)^k\over p-1}\ll\min\left(\log Y,\log\log 3q\right)^k.
\end{equation*}
\end{lemma}

\begin{proof}
Since $p-1\ge p/2$, it suffices to bound the sum with $p$ in place of $p-1$. By Mertens' estimate,
\begin{equation*}
\sum_{\substack{p\mid q\\ p\le Y}}{(\log p)^k\over p}\le\sum_{p\le Y}{(\log p)^k\over p}\ll(\log Y)^k.
\end{equation*}
For the bound in terms of $q$, put $L=\log 3q$. We may assume $L\ge e$, since otherwise $q\ll1$. Mertens' estimate again gives
\begin{equation*}
\sum_{\substack{p\mid q\\ p\le L}}{(\log p)^k\over p}\le\sum_{p\le L}{(\log p)^k\over p}\ll(\log L)^k.
\end{equation*}
Since $(\log t)^{k-1}/t$ is decreasing when $t\ge e$, one has
\begin{equation*}
\sum_{\substack{p\mid q\\ p>L}}{(\log p)^k\over p}\le{(\log L)^{k-1}\over L}\sum_{p\mid q}\log p\le{(\log L)^{k-1}\log q\over L}\le(\log L)^{k-1}.
\end{equation*}
Hence the sum is also $\ll(\log L)^k=(\log\log 3q)^k$.
\end{proof}

\begin{lemma}\label{lem:local-conductors}
Let $d$ be a squarefree divisor of $q$. The number of characters $\chi$ modulo $q$ with $(q_\chi,d)=1$ is $\varphi(q)\prod_{p\mid d}\varphi(p^{\nu_p(q)})^{-1}$.
\end{lemma}

\begin{proof}
By the Chinese remainder theorem, both sides are multiplicative in $d$ and $q$ respectively, so it suffices to verify this result at $q=p^e$ with $d=1$ or $d=p$. For $d=1$, both sides equal $\varphi(p^e)$. For $d=p$, the left side counts the characters modulo $p^e$ with $p\nmid q_\chi$, which precisely characterizes the principal character, while the right side is $\varphi(p^e)/\varphi(p^e)=1$.
\end{proof}

\begin{lemma}\label{lem:conductor-averages}
Let
\begin{equation*}
\mu_q={1\over\varphi(q)}\sum_{\chi\bmod q}\log q_\chi,\qquad\sigma_q^2={1\over\varphi(q)}\sum_{\chi\bmod q}\left(\log q_\chi-\mu_q\right)^2.
\end{equation*}
Then
\begin{equation*}
\mu_q=\log q-\sum_{p\mid q}{\log p\over p-1},\qquad\sigma_q^2\ll(\log\log 3q)^2.
\end{equation*}
\end{lemma}

\begin{proof}
The number of primitive characters modulo $d$ is $\varphi^*(d)=(\mu*\varphi)(d)$. By the convolution identity $\varphi^**\log=\varphi*(\mu*\log)=\varphi*\Lambda$,
\begin{equation*}
\sum_{\chi\bmod q}\log q_\chi=\sum_{d\mid q}\varphi^*(d)\log d=\varphi(q)\log q-(\varphi*\Lambda)(q).
\end{equation*}
Since $\sum_{r=0}^{e-1}\varphi(p^r)=(1*\varphi)(p^{e-1})=p^{e-1}$,
\begin{equation*}
\begin{aligned}
(\varphi*\Lambda)(q)&=\sum_{p^e\parallel q}\log p\sum_{j=1}^e\varphi\left({q\over p^j}\right)=\sum_{p^e\parallel q}\log p\varphi\left({q\over p^e}\right)\sum_{r=0}^{e-1}\varphi(p^r)\\
&=\varphi(q)\sum_{p\mid q}{\log p\over p-1}.
\end{aligned}
\end{equation*}
This proves the first claim. For the second, note that $\mu*\log^2=\Lambda\log+\Lambda*\Lambda$, so
\begin{equation*}
\begin{aligned}
\sum_{\chi\bmod q}\left(\log{q\over q_\chi}\right)^2&=(\varphi^**\log^2)(q)=\left(\varphi*(\Lambda\log+\Lambda*\Lambda)\right)(q)\\
&=\sum_{p^j\mid q}\varphi\left({q\over p^j}\right)j(\log p)^2+\sum_{p_1^{j_1}p_2^{j_2}\mid q}\varphi\left({q\over p_1^{j_1}p_2^{j_2}}\right)\log p_1\log p_2,
\end{aligned}
\end{equation*}
where $j,j_1,j_2\ge1$ and the pairs $(p_1^{j_1},p_2^{j_2})$ are ordered. Using $\varphi(q/m)\le\varphi(q)/\varphi(m)$ for $m\mid q$ and $\varphi(mn)\ge\varphi(m)\varphi(n)$,
\begin{equation*}
\begin{aligned}
\sigma_q^2&\le{1\over\varphi(q)}\sum_{\chi\bmod q}\left(\log{q\over q_\chi}\right)^2\le\sum_{p^j\mid q}{j(\log p)^2\over\varphi(p^j)}+\left(\sum_{p^j\mid q}{\log p\over\varphi(p^j)}\right)^2\\
&\ll\sum_{p\mid q}{(\log p)^2\over p-1}+\left(\sum_{p\mid q}{\log p\over p-1}\right)^2\ll(\log\log 3q)^2,
\end{aligned}
\end{equation*}
by \autoref{lem:mertens-q}.
\end{proof}

\begin{lemma}\label{lem:conductor-parity}
For $k\in\mathbb N$,
\begin{equation*}
\sum_{\chi\bmod q}\chi(-1)\left(\log q_\chi\right)^k\ll(\log q)^k.
\end{equation*}
\end{lemma}

\begin{proof}
By orthogonality and $\chi(-1)=\chi^*(-1)$,
\begin{equation*}
\mathbf 1_{d\le2}=\sum_{\chi\bmod d}\chi(-1)=\sum_{e\mid d}\sideset{}{^*}\sum_{\chi\bmod e}\chi(-1),
\end{equation*}
so, by M\"obius inversion,
\begin{equation*}
\sideset{}{^*}\sum_{\chi\bmod d}\chi(-1)=\mu(d)+\mu\left(\frac d2\right)\mathbf 1_{2\mid d}.
\end{equation*}
Hence
\begin{equation*}
\begin{aligned}
\sum_{\chi\bmod q}\chi(-1)\left(\log q_\chi\right)^k&=\sum_{d\mid q}(\log d)^k\sideset{}{^*}\sum_{\chi\bmod d}\chi(-1)=\sum_{d\mid q}\mu(d)(\log d)^k+\mathbf 1_{2\mid q}\sum_{e\mid q/2}\mu(e)(\log 2e)^k\\
&=\sum_{d\mid q}\mu(d)(\log d)^k+\mathbf 1_{2\mid q}\sum_{j=0}^k\binom kj(\log2)^{k-j}\sum_{e\mid q/2}\mu(e)(\log e)^j.
\end{aligned}
\end{equation*}
With $\Lambda_\ell=\mu*\log^\ell$, writing $\log e=\log r-\log(r/e)$ gives
\begin{equation*}
\sum_{e\mid r}\mu(e)(\log e)^j=\sum_{\ell=0}^j\binom j\ell(-1)^\ell(\log r)^{j-\ell}\Lambda_\ell(r)\ll(\log r)^j,
\end{equation*}
since $0\le\Lambda_\ell(r)\le(\log r)^\ell$. Thus the left side is $\ll(\log q)^k$.
\end{proof}

\begin{lemma}\label{lem:family-conductor}
Unconditionally,
\begin{equation*}
\left\langle\log q_\chi\right\rangle_q^\pm=\mu_q+O\left({\log q\over\varphi(q)}\right),\qquad\left\langle\left(\log q_\chi\right)^2\right\rangle_q^\pm=(\log q)^2+O\left(\log q\log\log 3q\right).
\end{equation*}
\end{lemma}

\begin{proof}
Since $q_{\chi_0}=1$, removing $\chi_0$ does not change the even sums, so
\begin{equation*}
\left\langle\left(\log q_\chi\right)^k\right\rangle_q^\pm={1\over\varphi(q)}\sum_{\chi\bmod q}\left(\log q_\chi\right)^k\pm{1\over\varphi(q)}\sum_{\chi\bmod q}\chi(-1)\left(\log q_\chi\right)^k.
\end{equation*}
By \autoref{lem:conductor-parity}, the second term is $O((\log q)^k/\varphi(q))$.

For the first term, \autoref{lem:conductor-averages} gives $\mu_q$ for $k=1$. For $k=2$, it gives, together with \autoref{lem:mertens-q},
\begin{equation*}
\begin{aligned}
{1\over\varphi(q)}\sum_{\chi\bmod q}\left(\log q_\chi\right)^2&=\mu_q^2+\sigma_q^2=\left(\log q+O(\log\log 3q)\right)^2+O\left((\log\log 3q)^2\right)\\
&=(\log q)^2+O(\log q\log\log 3q).
\end{aligned}
\end{equation*}
\end{proof}

When $\chi$ is not primitive, the explicit formula does not apply directly to $\psi_W(X,\chi)$, but it does after $\chi$ is replaced by $\chi^*$. Put
\begin{equation*}
\Delta(X,\chi)=\psi_W(X,\chi^*)-\psi_W(X,\chi)=\sum_{p\mid q}\sum_{j\ge1}(\log p)\chi^*(p^j)W(p^j/X).
\end{equation*}
Trivially $\Delta(X,\chi)\ll\log q$. On average over $\chi$, we have the following refinement.

\begin{lemma}\label{lem:Delta-average}
Put $\mathcal L=\min(\log 2X,\log\log 3q)$. Uniformly for $X\ge1$,
\begin{equation*}
{1\over\varphi(q)}\sum_{\chi\bmod q}|\Delta(X,\chi)|^2\ll\mathcal L^2.
\end{equation*}
\end{lemma}

\begin{proof}
For $p\mid q$, $\chi^*(p^j)\ne0$ exactly when $p\nmid q_\chi$, and then $|\chi^*(p^j)|=1$. Since $W$ has compact support, $W(p^j/X)\ne0$ forces $p^j\asymp X$, so for each $p$, there are $\ll1$ such $j$ and none unless $p\ll X$. Hence
\begin{equation*}
|\Delta(X,\chi)|\ll B(\chi),\qquad B(\chi)=\sum_{\substack{p\mid q,\ p\nmid q_\chi\\ p\ll X}}\log p.
\end{equation*}
Expanding the square,
\begin{equation*}
\begin{aligned}
{1\over\varphi(q)}\sum_{\chi\bmod q}|\Delta(X,\chi)|^2&\ll{1\over\varphi(q)}\sum_{\chi\bmod q}B(\chi)^2\\
&=\sum_{\substack{p_1,p_2\mid q\\ p_1,p_2\ll X}}(\log p_1)(\log p_2){1\over\varphi(q)}\sum_{\chi\bmod q}\mathbf 1_{p_1\nmid q_\chi}\mathbf 1_{p_2\nmid q_\chi}\\
&=\sum_{\substack{p\mid q\\ p\ll X}}(\log p)^2{1\over\varphi(q)}\sum_{\chi\bmod q}\mathbf 1_{p\nmid q_\chi}\\
&\quad+\sum_{\substack{p_1,p_2\mid q,\ p_1\ne p_2\\ p_1,p_2\ll X}}(\log p_1)(\log p_2){1\over\varphi(q)}\sum_{\chi\bmod q}\mathbf 1_{p_1\nmid q_\chi}\mathbf 1_{p_2\nmid q_\chi}.
\end{aligned}
\end{equation*}
By \autoref{lem:local-conductors}, the inner averages are $\varphi(p^{\nu_p(q)})^{-1}$ and $\varphi(p_1^{\nu_{p_1}(q)})^{-1}\varphi(p_2^{\nu_{p_2}(q)})^{-1}$. Since $\varphi(p^{\nu_p(q)})\ge p-1$, the above is
\begin{equation*}
\begin{aligned}
&\ll\sum_{\substack{p\mid q\\ p\ll X}}{(\log p)^2\over\varphi(p^{\nu_p(q)})}+\sum_{\substack{p_1,p_2\mid q,\ p_1\ne p_2\\ p_1,p_2\ll X}}{(\log p_1)(\log p_2)\over\varphi(p_1^{\nu_{p_1}(q)})\varphi(p_2^{\nu_{p_2}(q)})}\\
&\le\sum_{\substack{p\mid q\\ p\ll X}}{(\log p)^2\over p-1}+\left(\sum_{\substack{p\mid q\\ p\ll X}}{\log p\over p-1}\right)^2\ll\mathcal L^2,
\end{aligned}
\end{equation*}
by \autoref{lem:mertens-q}.
\end{proof}

\subsection{Sums over primes}\label{subsec:prime-sums}

\begin{lemma}\label{lem:prime-square}
For $X\ge1$,
\begin{equation*}
\sum_{n\ge1}\Lambda(n)^2\left|W\left({n\over X}\right)\right|^2=X\log X\int_0^\infty|W(u)|^2\mathrm d u+XM_W+O\left(\sqrt X\log(2X)\right).
\end{equation*}
\end{lemma}

\begin{proof}
Put $U=|W|^2$. Since $\Lambda(n)^2=\Lambda(n)\log n$ unless $n=p^k$ with $k\ge2$,
\begin{equation*}
\sum_{n\ge1}\left(\Lambda(n)\log n-\Lambda(n)^2\right)U\left({n\over X}\right)\ll\sum_{\substack{p^k\asymp X\\ k\ge2}}\log p\log p^k\ll\log(2X)\sum_{p\ll\sqrt X}\log p\ll\sqrt X\log(2X).
\end{equation*}
By Mellin inversion and moving the line of integration to $\operatorname{Re}s=-\frac12$,
\begin{equation*}
\begin{aligned}
\sum_{n\ge1}\Lambda(n)\log nU\left({n\over X}\right)&={1\over2\pi i}\int_{(2)}\left({\zeta'\over\zeta}\right)'(s)\widetilde U(s)X^s\mathrm d s\\
&=X\left(\widetilde U(1)\log X+\widetilde U'(1)\right)-\sum_\rho X^\rho\left(\widetilde U(\rho)\log X+\widetilde U'(\rho)\right)\\
&\quad+{1\over2\pi i}\int_{(-\frac12)}\left({\zeta'\over\zeta}\right)'(s)\widetilde U(s)X^s\mathrm d s.
\end{aligned}
\end{equation*}
Observe that
\begin{equation*}
\begin{aligned}
&\widetilde U(1)=\int_0^\infty U(u)\mathrm d u,\qquad\widetilde U'(1)=\int_0^\infty U(u)\log u\mathrm d u,\\
&|X^\rho|=\sqrt X,\qquad\widetilde U(\rho),\widetilde U'(\rho)\ll(1+|\gamma|)^{-2},
\end{aligned}
\end{equation*}
$\sum_\rho(1+|\gamma|)^{-2}<\infty$, and the last integral is $O(X^{-1/2})$, so we conclude.
\end{proof}

The pairs of primes whose difference is a nonzero multiple of $N$ combine into
\begin{equation*}
B_W^-(X,N)=\sum_{\substack{m,n\ge1,\ m\ne n\\ m\equiv n\pmod N}}\Lambda(m)\Lambda(n)W\left({m\over X}\right)\overline{W\left({n\over X}\right)}=\sum_{k\ge1}2\operatorname{Re}R_W^-(X,kN),
\end{equation*}
where the second expression uses $R_W^-(X,-h)=\overline{R_W^-(X,h)}$, which follows from the substitution $n\mapsto n-h$ since $\operatorname{supp}W\subset(0,\infty)$.

\begin{lemma}\label{lem:G-difference}
Uniformly for $X\ge1$,
\begin{equation*}
\begin{aligned}
G_W(X,N)&=X\log X\|W\|_{L^2}^2+XM_W+B_W^-(X,N)-{|\psi_W(X,\chi_0)|^2\over\varphi(N)}\\
&\quad+O\left(\sqrt X\log(2X)+\log(2X)\min(X,\log N)\right).
\end{aligned}
\end{equation*}
\end{lemma}

\begin{proof}
Expanding the square in \eqref{eq:G-characters},
\begin{equation*}
G_W(X,N)=\sum_{\substack{m\equiv n\pmod N\\ (mn,N)=1}}\Lambda(m)\Lambda(n)W\left({m\over X}\right)\overline{W\left({n\over X}\right)}-{|\psi_W(X,\chi_0)|^2\over\varphi(N)}.
\end{equation*}
If $m\equiv\pm n\pmod N$, $p\mid N$, and $p\mid m$, then $p\mid n$. Hence, a pair with $(mn,N)>1$ and $\Lambda(m)\Lambda(n)W(m/X)W(n/X)\ne0$ has $m=p^r$ and $n=p^s$ with $p\mid N$ and $p^r,p^s\asymp X$, or
\begin{equation*}
r,s={\log X\over\log p}+O(1),
\end{equation*}
so these pairs contribute
\begin{equation}\label{eq:noncoprime-pairs}
\ll\sum_{\substack{p\mid N\\ p\ll X}}(\log p)^2\le\log(2X)\sum_{\substack{p\mid N\\ p\ll X}}\log p\ll\log(2X)\min(X,\log N).
\end{equation}
Removing the condition $(mn,N)=1$ and writing $m=n+kN$ with $k\in\mathbb Z$, the sum above is $R_W^-(X,0)+B_W^-(X,N)+O(\log(2X)\min(X,\log N))$, where $R_W^-(X,0)$ is the sum in \autoref{lem:prime-square}. That lemma gives the claim.
\end{proof}

\begin{lemma}\label{lem:FG-difference}
For each $W$, \eqref{eq:FG-variance} holds uniformly for $X^{1/2}\le N\ll X$ if and only if, uniformly in the same range,
\begin{equation}\label{eq:difference-HL}
B_W^-(X,N)=2X\sum_{k\ge1}\mathfrak S(kN)\operatorname{Re}J_W\left({kN\over X}\right)+O\left(X^{3/2}N^{-1+\varepsilon}\right).
\end{equation}
\end{lemma}

\begin{proof}
Under RH, $\psi_W(X,\chi_0)=X\int_0^\infty W(u)\mathrm d u+O(\sqrt X+\log N)$, so
\begin{equation*}
{|\psi_W(X,\chi_0)|^2\over\varphi(N)}={X^2\over\varphi(N)}\left|\int_0^\infty W(u)\mathrm d u\right|^2+O\left({X^{3/2}+X\log N+(\log N)^2\over\varphi(N)}\right).
\end{equation*}
Since $X\gg N$ and $\varphi(N)\gg N/\log\log 3N$, this error and that of \autoref{lem:G-difference} are $\ll X^{3/2}N^{-1+\varepsilon}$, so \autoref{lem:G-difference} gives
\begin{equation*}
\begin{aligned}
G_W(X,N)&=X\log X\|W\|_{L^2}^2+XM_W+B_W^-(X,N)\\
&\quad-{X^2\over\varphi(N)}\left|\int_0^\infty W(u)\mathrm d u\right|^2+O\left(X^{3/2}N^{-1+\varepsilon}\right).
\end{aligned}
\end{equation*}
Comparing this with \eqref{eq:FG-variance} gives the claim.
\end{proof}

\begin{remark}\label{rem:FG-difference}
Both sides of \eqref{eq:difference-HL} vanish when $X/N$ is sufficiently small, so \FG{} is equivalent to \eqref{eq:difference-HL} for every $W$, uniformly for $N\ge X^{1/2}$.
\end{remark}

The following is a smooth analog of a consequence of GRH due to Turán~\cite{TuranPrimzahlen1937}.

\begin{lemma}[Turán]\label{lem:G-bound}
Let $G_W$ be the Hooley variance \eqref{eq:G-characters}. Then
\begin{equation*}
G_W(X,N)\ll
\begin{cases}
X\log 2X,&1\le X\le N,\\
X(\log N)^2,&X\ge1.
\end{cases}
\end{equation*}
\end{lemma}

\begin{proof}
Since a variance is at most the second moment, for $X\le N$,
\begin{equation*}
\begin{aligned}
G_W(X,N)&\le\sum_{\substack{m,n\ge1\\ m\equiv n\pmod N}}\Lambda(m)\Lambda(n)\left|W\left({m\over X}\right)W\left({n\over X}\right)\right|\ll\sum_{n\ll X}\Lambda(n)\sum_{\substack{m\ll X\\ m\equiv n\pmod N}}\Lambda(m)\\
&\ll\left(1+{X\over N}\right)\log 2X\sum_{n\ll X}\Lambda(n)\ll X\log 2X.
\end{aligned}
\end{equation*}
For $\chi\ne\chi_0$, applying \autoref{lem:EF-W} to $\chi^*$ gives
\begin{align*}
X^{-1/2}\psi_W(X,\chi)
&=X^{-1/2}W(1/X)\log q_\chi-\sum_{\gamma_{\chi^*}}f(\gamma_{\chi^*})X^{i\gamma_{\chi^*}} \\
&\quad-X^{-1/2}\Delta(X,\chi)+O\left(X^{-1/2}\right).
\end{align*}
The first term is $\ll\log N$. The $\gamma_{\chi^*}$ are real, and the number of $\gamma_{\chi^*}$ with $|\gamma_{\chi^*}-T|\le1$ is $\ll\log(q_\chi(|T|+2))$ (see, e.g., \cite[Chapter~16]{DavenportMultiplicative2000}). Combining this with the decay of $f$ gives
\begin{equation*}
\sum_{\gamma_{\chi^*}}|f(\gamma_{\chi^*})|\ll\sum_{\gamma_{\chi^*}}(1+|\gamma_{\chi^*}|)^{-2}\ll\log N.
\end{equation*}
Hence, by \eqref{eq:G-characters}, Cauchy--Schwarz, and \autoref{lem:Delta-average},
\begin{equation*}
G_W(X,N)\ll X(\log N)^2+{1\over\varphi(N)}\sum_{\chi\bmod N}|\Delta(X,\chi)|^2+1\ll X(\log N)^2.\qedhere
\end{equation*}
\end{proof}

\subsection{The form factor}\label{subsec:form-factor}

\begin{lemma}\label{lem:FF-expansion}
Uniformly for $\alpha\ge0$,
\begin{align*}
K_f^\pm(\alpha,N)
&=S_f^\pm(\alpha,N)+{1\over N^\alpha}\left\langle|\psi_W(N^\alpha,\chi)|^2\right\rangle_N^\pm \\
&\quad+O\left(\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|+\min\left(1,N^{\varepsilon-\alpha/2}\right)\right),
\end{align*}
where $S_f^+(\alpha,N)$ is defined by \eqref{eq:spike} with $\langle\cdot\rangle_N^+$ in place of $\langle\cdot\rangle_N^-$.
\end{lemma}

\begin{proof}
Put $X=N^\alpha\ge1$ and $\mathcal L=\min(\log 2X,\log\log 3N)$. Applying \autoref{lem:EF-W} to $\chi^*$ and writing $\psi_W(X,\chi^*)=\psi_W(X,\chi)+\Delta(X,\chi)$, we obtain
\begin{equation*}
\sum_{\gamma_{\chi^*}}f(\gamma_{\chi^*})X^{i\gamma_{\chi^*}}=A_\chi-{\psi_W(X,\chi)\over\sqrt X}+E_\chi,
\end{equation*}
where
\begin{equation}\label{eq:A-chi}
A_\chi={W(1/X)\over\sqrt X}\log q_\chi={1\over2\pi}\widehat f\left(-{\alpha\log N\over2\pi}\right)\log q_\chi,
\end{equation}
\begin{equation*}
E_\chi=-{\Delta(X,\chi)\over\sqrt X}+O\left({1\over\sqrt X}\right).
\end{equation*}
Thus, $\langle|A_\chi|^2\rangle_N^\pm=S_f^\pm(\alpha,N)$, and \autoref{lem:Delta-average} gives
\begin{equation}\label{eq:E-bounds}
\left\langle|E_\chi|^2\right\rangle_N^\pm\ll{1\over X}+{1\over X\varphi(N)}\sum_{\chi\bmod N}|\Delta(X,\chi)|^2\ll{\mathcal L^2\over X}.
\end{equation}
Since $\langle a(\chi)\rangle_N^\pm\le2\langle a(\chi)\rangle_N$ for $a\ge0$, \eqref{eq:G-characters} gives
\begin{equation*}
{1\over X}\left\langle|\psi_W(X,\chi)|^2\right\rangle_N^\pm\le{2G_W(X,N)\over X}.
\end{equation*}
Expanding the square,
\begin{equation*}
K_f^\pm(\alpha,N)=\left\langle|A_\chi|^2\right\rangle_N^\pm+{1\over X}\left\langle|\psi_W(X,\chi)|^2\right\rangle_N^\pm+\mathcal E,
\end{equation*}
where
\begin{equation*}
\begin{aligned}
\mathcal E&=2\operatorname{Re}\left\langle A_\chi\left(-{\overline{\psi_W(X,\chi)}\over\sqrt X}+\overline{E_\chi}\right)\right\rangle_N^\pm\\
&\quad-{2\over\sqrt X}\operatorname{Re}\left\langle\psi_W(X,\chi)\overline{E_\chi}\right\rangle_N^\pm+\left\langle|E_\chi|^2\right\rangle_N^\pm.
\end{aligned}
\end{equation*}
By Cauchy--Schwarz,
\begin{align}
|\mathcal E|&\le2\left(\left\langle|A_\chi|^2\right\rangle_N^\pm\right)^{1/2}\left(X^{-1/2}\left(\left\langle|\psi_W(X,\chi)|^2\right\rangle_N^\pm\right)^{1/2}+\left(\left\langle|E_\chi|^2\right\rangle_N^\pm\right)^{1/2}\right)\label{eq:E-first-line}\\
&\quad+2X^{-1/2}\left(\left\langle|\psi_W(X,\chi)|^2\right\rangle_N^\pm\right)^{1/2}\left(\left\langle|E_\chi|^2\right\rangle_N^\pm\right)^{1/2}+\left\langle|E_\chi|^2\right\rangle_N^\pm.\label{eq:E-second-line}
\end{align}
Since $W$ has compact support, \eqref{eq:A-chi} shows that $A_\chi=0$ unless $X\ll1$, so the right side of \eqref{eq:E-first-line} vanishes unless $X\ll1$. When $X\ll 1$, the two terms in parentheses are $O(1)$. Since
\begin{equation*}
S_f^\pm(\alpha,N)^{1/2}\le{1\over2\pi}\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|,
\end{equation*}
the right side of \eqref{eq:E-first-line} is $\ll\log N|\widehat f(-{\alpha\log N\over2\pi})|$.

For \eqref{eq:E-second-line}, it follows from \eqref{eq:E-bounds} and \autoref{lem:G-bound} that
\begin{equation*}
X^{-1/2}\left(\left\langle|\psi_W(X,\chi)|^2\right\rangle_N^\pm\right)^{1/2}\left(\left\langle|E_\chi|^2\right\rangle_N^\pm\right)^{1/2}\ll
\begin{cases}
\sqrt{\log 2X}\mathcal LX^{-1/2},&X\le N,\\
\log N\log\log 3NX^{-1/2},&X>N,
\end{cases}
\end{equation*}
and $\langle|E_\chi|^2\rangle_N^\pm\ll\mathcal L^2X^{-1}$.
Since $\mathcal L\le\log 2X$, both terms of \eqref{eq:E-second-line} are $\ll\min(1,N^{\varepsilon-\alpha/2})$.
\end{proof}

\begin{lemma}\label{lem:FF-primes}
Uniformly for $\alpha\ge0$,
\begin{equation}\label{eq:FF-correlations}
\begin{aligned}
K_f^-(\alpha,N)&=S_f^-(\alpha,N)+\alpha\mathcal N_f(N)+M_W+{B_W^-(N^\alpha,N)-B_W^+(N^\alpha,N)\over N^\alpha}\\
&\quad+O\left(\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|+\min\left(\log\log 3N,N^{\varepsilon-\alpha/2}\right)\right).
\end{aligned}
\end{equation}
Equivalently, in terms of the Hooley variance,
\begin{equation}\label{eq:FF-correlations-G}
\begin{aligned}
K_f^-(\alpha,N)&=S_f^-(\alpha,N)+{G_W(N^\alpha,N)-B_W^+(N^\alpha,N)\over N^\alpha}+{|\psi_W(N^\alpha,\chi_0)|^2\over N^\alpha\varphi(N)}\\
&\quad+O\left(\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|+\min\left(\log\log 3N,N^{\varepsilon-\alpha/2}\right)\right).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Put $X=N^\alpha\ge1$. Since $\langle a(\chi)\rangle_N^-={1\over\varphi(N)}\sum_{\chi\bmod N}(1-\chi(-1))a(\chi)$,
\begin{equation*}
\left\langle|\psi_W(X,\chi)|^2\right\rangle_N^-={1\over\varphi(N)}\sum_{\chi\bmod N}|\psi_W(X,\chi)|^2-{1\over\varphi(N)}\sum_{\chi\bmod N}\chi(-1)|\psi_W(X,\chi)|^2.
\end{equation*}
By \eqref{eq:G-characters}, the first term is
\begin{equation*}
G_W(X,N)+\varphi(N)^{-1}|\psi_W(X,\chi_0)|^2.
\end{equation*}
Expanding the square in the second and using the orthogonality of characters,
\begin{equation*}
{1\over\varphi(N)}\sum_{\chi\bmod N}\chi(-1)|\psi_W(X,\chi)|^2=\sum_{\substack{m+n\equiv0\pmod N\\ (mn,N)=1}}\Lambda(m)\Lambda(n)W\left({m\over X}\right)\overline{W\left({n\over X}\right)}.
\end{equation*}
By \eqref{eq:noncoprime-pairs}, relaxing the condition $(mn,N)=1$ introduces an error of $\ll\log(2X)\min(X,\log N)$, so the second term is
\begin{equation*}
B_W^+(X,N)+O(\log(2X)\min(X,\log N)),
\end{equation*}
and
\begin{align*}
{1\over X}\left\langle|\psi_W(X,\chi)|^2\right\rangle_N^-
&={G_W(X,N)-B_W^+(X,N)\over X}+{|\psi_W(X,\chi_0)|^2\over X\varphi(N)} \\
&\quad+O\left({\log(2X)\min(X,\log N)\over X}\right).
\end{align*}
Substituting into \autoref{lem:FF-expansion} gives the expansion in \eqref{eq:FF-correlations-G} with the error
\begin{equation*}
\ll\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|+\log(2X)\min\left(1,{\log N\over X}\right)+\min\left(1,N^{\varepsilon-\alpha/2}\right).
\end{equation*}
The maximum of $\log(2t)\min(1,\log N/t)$ is attained at $t\asymp\log N$, so the second term is $\ll\min(\log\log 3N,N^{\varepsilon-\alpha/2})$, and the error is that of \eqref{eq:FF-correlations-G}. Substituting \autoref{lem:G-difference} into \eqref{eq:FF-correlations-G} and using \eqref{eq:plancherel} gives \eqref{eq:FF-correlations} with the additional error
\begin{equation*}
\ll{\log 2X\over\sqrt X}+\log(2X)\min\left(1,{\log N\over X}\right)\ll\min\left(\log\log 3N,N^{\varepsilon-\alpha/2}\right),
\end{equation*}
which is again within the error of \eqref{eq:FF-correlations}.
\end{proof}

\subsection{Summing the singular series}\label{subsec:singular-series}

\begin{lemma}\label{lem:SS}
Let $V\in C_c^\infty([0,\infty))$ and let $q\ge1$ be an integer. All implied constants below may depend on $V$. This dependence is suppressed. Unconditionally, for every $Y>0$,
\begin{equation}\label{eq:SS}
\begin{aligned}
\sum_{k\ge1}\mathfrak S(kq)V\left({k\over Y}\right)&={qY\over\varphi(q)}\int_0^\infty V(t)\mathrm d t-{V(0)\over2}\left(\log Y+\gamma_0+\log2\pi+\sum_{p\mid q}{\log p\over p-1}\right)\\
&\quad+\frac12\int_0^\infty(\log t)V'(t)\mathrm d t+\mathcal R_V(Y,q).
\end{aligned}
\end{equation}
For every $\eta>0$, uniformly for $0<\theta<\frac12$,
\begin{equation}\label{eq:SS-fixed}
\mathcal R_V(Y,q)\ll_\eta{Y^{-\theta}q^\eta\over\theta(1-2\theta)}.
\end{equation}
If $Y\ge1$ and $qY\ge2$, then for every $\eta>0$,
\begin{equation}\label{eq:SS-error}
\mathcal R_V(Y,q)\ll\min\left(Y^{-\frac12}(qY)^\eta,\left(\log\log(3qY)\right)^3\right).
\end{equation}
\end{lemma}

\begin{proof}
By Mellin inversion,
\begin{equation*}
\sum_{k\ge1}\mathfrak S(kq)V\left({k\over Y}\right)={1\over2\pi i}\int_{(2)}Y^sD_q(s)\widetilde V(s)\mathrm d s,\qquad D_q(s)=\sum_{k\ge1}{\mathfrak S(kq)\over k^s}\quad(\operatorname{Re}s>1).
\end{equation*}
Put
\begin{equation*}
2_q={2\over(2,q)}=
\begin{cases}
1,&2\mid q,\\
2,&2\nmid q.
\end{cases}
\end{equation*}
By the defining product,
\begin{equation*}
2_q\nmid k\implies\mathfrak S(kq)=0,\qquad\mathfrak S(2_q\ell q)=\mathfrak S(2q)\prod_{\substack{p\mid\ell\\ p\nmid2q}}\left(1+{1\over p-2}\right),
\end{equation*}
\begin{equation*}
D_q(s)=2_q^{-s}\mathfrak S(2q)\zeta(s)\prod_{p\nmid2q}\left(1+{p^{-s}\over p-2}\right)=2_q^{-s}\mathfrak S(2q)\zeta(s)\zeta(s+1)F_q(s)\qquad(\operatorname{Re}s>1),
\end{equation*}
where
\begin{equation*}
F_q(s)=\left(1-2^{-s-1}\right)\prod_{\substack{p\mid q\\ p>2}}\left(1-p^{-s-1}\right)\prod_{p\nmid2q}\left(1+{p^{-s}\over p-2}\right)\left(1-p^{-s-1}\right)=G(s)H_q(s),
\end{equation*}
\begin{equation*}
G(s)=\left(1-2^{-s-1}\right)\prod_{p>2}\left(1+{p^{-s}\over p-2}\right)\left(1-p^{-s-1}\right),\qquad H_q(s)=\prod_{\substack{p\mid q\\ p>2}}\left(1+{p^{-s}\over p-2}\right)^{-1}.
\end{equation*}
The products $G$ and $F_q$ converge absolutely and locally uniformly for $\operatorname{Re}s>-\frac12$ and thus are holomorphic in this half-plane. Integration by parts gives the continuation of $\widetilde V$:
\begin{equation*}
\widetilde V(s)=\int_0^\infty V(t)t^{s-1}\mathrm d t\quad(\operatorname{Re}s>0),
\end{equation*}
\begin{equation*}
\widetilde V(s)=-{1\over s}\int_0^\infty V'(t)t^s\mathrm d t\quad(\operatorname{Re}s>-1,\ s\ne0),
\end{equation*}
\begin{equation*}
\int_0^\infty V'(t)\mathrm d t=-V(0),
\end{equation*}
\begin{equation*}
\widetilde V(s)={V(0)\over s}-\int_0^\infty(\log t)V'(t)\mathrm d t+O(s)\quad(s\to0).
\end{equation*}
For $0<\theta<\frac12$, shifting the contour to $\operatorname{Re}s=-\theta$ gives
\begin{equation*}
\sum_{k\ge1}\mathfrak S(kq)V\left({k\over Y}\right)=\left(\operatorname*{Res}_{s=1}+\operatorname*{Res}_{s=0}\right)\left(Y^sD_q(s)\widetilde V(s)\right)+\mathcal R_V(Y,q),
\end{equation*}
\begin{equation*}
\mathcal R_V(Y,q)={1\over2\pi i}\int_{(-\theta)}Y^s\zeta(s)\zeta(s+1)2_q^{-s}\mathfrak S(2q)F_q(s)\widetilde V(s)\mathrm d s.
\end{equation*}
The singularity at $s=1$ is a simple pole from the factor $\zeta(s)$, with residue
\begin{equation*}
\operatorname*{Res}_{s=1}\left(Y^sD_q(s)\widetilde V(s)\right)={Y\over2_q}\mathfrak S(2q)\zeta(2)F_q(1)\widetilde V(1)={qY\over\varphi(q)}\int_0^\infty V(t)\mathrm d t.
\end{equation*}
The singularity at $s=0$ is a double pole, and
\begin{equation*}
F_q(0)=\frac12\prod_{\substack{p\mid q\\ p>2}}{p-1\over p}\prod_{p\nmid2q}{(p-1)^2\over p(p-2)}={1\over\mathfrak S(2q)},
\end{equation*}
\begin{equation*}
{F_q'(0)\over F_q(0)}=\log2+\sum_{\substack{p\mid q\\ p>2}}{\log p\over p-1}=\log2_q+\sum_{p\mid q}{\log p\over p-1},
\end{equation*}
\begin{equation*}
2_q^{-s}\mathfrak S(2q)F_q(s)=1+s\sum_{p\mid q}{\log p\over p-1}+O(s^2).
\end{equation*}
With the Laurent expansions $\zeta(s)=-\frac12-\frac12(\log2\pi)s+O(s^2)$ and $\zeta(s+1)=s^{-1}+\gamma_0+O(s)$,
\begin{equation*}
D_q(s)=-{1\over2s}-\frac12\left(\gamma_0+\log2\pi+\sum_{p\mid q}{\log p\over p-1}\right)+O(s),
\end{equation*}
\begin{equation*}
Y^s=1+s\log Y+O(s^2),
\end{equation*}
\begin{equation*}
\operatorname*{Res}_{s=0}\left(Y^sD_q(s)\widetilde V(s)\right)=-{V(0)\over2}\left(\log Y+\gamma_0+\log2\pi+\sum_{p\mid q}{\log p\over p-1}\right)+\frac12\int_0^\infty(\log t)V'(t)\mathrm d t.
\end{equation*}
This proves \eqref{eq:SS}. For the remainder, uniformly for $0<\theta<\frac12$ and $-\theta\le\operatorname{Re}s\le2$,
\begin{equation*}
\left|\left(1+{p^{-s}\over p-2}\right)\left(1-p^{-s-1}\right)\right|\le1+{2p^\theta+p^{2\theta}\over p(p-2)}\le\left(1+p^{-2+2\theta}\right)\exp\left(O\left(p^{-\frac32}\right)\right),
\end{equation*}
\begin{equation*}
\prod_{p\nmid2q}\left|\left(1+{p^{-s}\over p-2}\right)\left(1-p^{-s-1}\right)\right|\ll\prod_{p>2}\left(1+p^{-2+2\theta}\right)\le\zeta(2-2\theta)\ll{1\over1-2\theta}.
\end{equation*}
Consequently, for every $\eta>0$,
\begin{equation}\label{eq:F-bound}
\mathfrak S(2q)|F_q(s)|\ll{\mathfrak S(2q)\over1-2\theta}\prod_{p\mid q}\left(1+p^{-1+\theta}\right)\ll{4^{\omega(q)}\over1-2\theta}\ll_\eta{q^\eta\over1-2\theta}.
\end{equation}
Uniformly for $0<\theta<\frac12$ and $s=-\theta+it$, the polynomial growth of $\zeta$ and the rapid decay of $\widetilde V$ give
\begin{equation}\label{eq:vertical-bound}
|\zeta(s)\zeta(s+1)\widetilde V(s)|\ll(1+|t|)^{-2}\qquad(|t|\ge1),
\end{equation}
and, for $|t|\le1$,
\begin{equation*}
\zeta(s)\ll1,\qquad\zeta(s+1)\ll|s|^{-1},\qquad\widetilde V(s)\ll|s|^{-1},
\end{equation*}
so that
\begin{equation*}
|\zeta(s)\zeta(s+1)\widetilde V(s)|\ll\left(\theta^2+t^2\right)^{-1}.
\end{equation*}
By \eqref{eq:F-bound}, \eqref{eq:vertical-bound}, and the bound above,
\begin{equation}\label{eq:SS-remainder}
\begin{aligned}
\mathcal R_V(Y,q)&\ll{Y^{-\theta}\mathfrak S(2q)\over1-2\theta}\prod_{p\mid q}\left(1+p^{-1+\theta}\right)\left(\int_{-1}^1{\mathrm d t\over\theta^2+t^2}+\int_{|t|>1}(1+|t|)^{-2}\mathrm d t\right)\\
&\ll{Y^{-\theta}\mathfrak S(2q)\over\theta(1-2\theta)}\prod_{p\mid q}\left(1+p^{-1+\theta}\right)\ll_\eta{Y^{-\theta}q^\eta\over\theta(1-2\theta)}.
\end{aligned}
\end{equation}
This proves \eqref{eq:SS-fixed}. For $0<\eta<\frac12$, take $\theta=\frac12-\frac\eta2$ in \eqref{eq:SS-fixed}:
\begin{equation*}
\mathcal R_V(Y,q)\ll_\eta Y^{-\theta}q^{\frac\eta2}=Y^{-\frac12}(qY)^{\frac\eta2}\ll Y^{-\frac12}(qY)^\eta.
\end{equation*}
For the second estimate in \eqref{eq:SS-error}, \eqref{eq:SS-remainder} gives, uniformly for $0<\theta\le\frac14$,
\begin{equation*}
\mathcal R_V(Y,q)\ll{Y^{-\theta}\mathfrak S(2q)\over\theta}\prod_{p\mid q}\left(1+p^{-1+\theta}\right).
\end{equation*}
For sufficiently large $qY$, put $L=\log(qY)$ and $\theta=1/\log L$. Since $Y\ge1$, $Y^{-\theta}\le1$. The inequality $e^u\le1+ue^u$ for $u\ge0$, applied with $u=\theta\log p\le1$, gives
\begin{equation*}
p^\theta-1\le\theta(\log p)p^\theta\le e\theta\log p\qquad(p\le L).
\end{equation*}
Hence
\begin{equation*}
\sum_{p\le L}p^{-1+\theta}\le\sum_{p\le L}{1\over p}+e\theta\sum_{p\le L}{\log p\over p}\le\log\log L+O(1).
\end{equation*}
By Rankin's trick,
\begin{equation*}
\sum_{\substack{p\mid q\\ p>L}}p^{-1+\theta}\ll{\log q\over L^{1-\theta}\log L}\ll1.
\end{equation*}
Combining these bounds,
\begin{equation*}
\prod_{p\mid q}\left(1+p^{-1+\theta}\right)\le\exp\left(\sum_{p\mid q}p^{-1+\theta}\right)\ll\log L.
\end{equation*}
Likewise,
\begin{equation*}
\log\mathfrak S(2q)=\sum_{\substack{p\mid q\\ p>2}}\log{p-1\over p-2}+\log(2C_2)=\sum_{\substack{p\mid q\\ p>2}}{1\over p}+O(1)\le\log\log L+O(1),
\end{equation*}
and therefore
\begin{equation*}
\mathcal R_V(Y,q)\ll\theta^{-1}(\log L)^2=\left(\log\log(3qY)\right)^3.\qedhere
\end{equation*}
\end{proof}

\begin{lemma}\label{lem:SS-W}
Let $T_W$ and $U_W$ be as in \eqref{eq:T-def} and \eqref{eq:U-def}.
\begin{enumerate}[label=(\alph*)]
\item Uniformly for $X\ge N$,
\begin{equation*}
\begin{aligned}
2\sum_{k\ge1}\mathfrak S(kN)\operatorname{Re}J_W\left({kN\over X}\right)&={X\over\varphi(N)}\left|\int_0^\infty W(u)\mathrm d u\right|^2\\
&\quad-\left(\log{X\over N}+\gamma_0+\log2\pi+\sum_{p\mid N}{\log p\over p-1}\right)\|W\|_{L^2}^2\\
&\quad+T_W+O\left(\min\left(\left({N\over X}\right)^{1/2}X^\varepsilon,(\log\log 3X)^3\right)\right).
\end{aligned}
\end{equation*}
\item Uniformly for $X\ge N$,
\begin{equation*}
\begin{aligned}
\sum_{k\ge1}\mathfrak S(kN)(W*\overline W)\left({kN\over X}\right)&={X\over\varphi(N)}\left|\int_0^\infty W(u)\mathrm d u\right|^2+U_W\\
&\quad+O\left(\min\left(\left({N\over X}\right)^{1/2}X^\varepsilon,(\log\log 3X)^3\right)\right).
\end{aligned}
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
The kernels $2\operatorname{Re}J_W$ and $W*\overline W$ are smooth and compactly supported on $[0,\infty)$. Since the support of $W$ is bounded away from zero, $W*\overline W$ vanishes in a neighborhood of zero, whereas
\begin{equation*}
2\operatorname{Re}J_W(0)=2\int_0^\infty|W(u)|^2\mathrm d u,\qquad(W*\overline W)(0)=0.
\end{equation*}
By Fubini,
\begin{equation*}
\int_0^\infty(W*\overline W)(t)\mathrm d t=\int_0^\infty\int_0^\infty W(u)\overline{W(v)}\mathrm d u\mathrm d v=\left|\int_0^\infty W(u)\mathrm d u\right|^2,
\end{equation*}
\begin{equation*}
\int_0^\infty2\operatorname{Re}J_W(t)\mathrm d t=2\operatorname{Re}\iint_{0<u<v}W(v)\overline{W(u)}\mathrm d u\mathrm d v=\left|\int_0^\infty W(u)\mathrm d u\right|^2.
\end{equation*}
By definition,
\begin{equation*}
T_W=\operatorname{Re}\int_0^\infty(\log t)\left(\int_0^\infty W'(u+t)\overline{W(u)}\mathrm d u\right)\mathrm d t,\qquad U_W=\frac12\int_0^\infty(\log t)(W*\overline W)'(t)\mathrm d t.
\end{equation*}
Apply \eqref{eq:SS} of \autoref{lem:SS} with $V=2\operatorname{Re}J_W$ and with $V=W*\overline W$, $q=N$, and $Y=X/N$. The remainders are bounded by \eqref{eq:SS-error} with $Y\ge1$ and $qY=X$.
\end{proof}

\section{Proofs of main propositions}\label{sec:proofs}

\subsection{Proofs of Propositions~\ref{prop:congruence-goldbach} and~\ref{prop:HL-FG}}\label{subsec:proofs-equivalences}

The implications (i)$\Rightarrow$(ii) and (ii)$\Rightarrow$(iii) of \autoref{prop:congruence-goldbach} are straightforward, and the remaining implication (iii)$\Rightarrow$(i) rests on the following uniform boundedness principle for quadratic forms.

\begin{lemma}\label{lem:uniform-boundedness}
Let $\mathcal Z$ be a Fr\'echet space, and let $\{Q_N:\mathcal Z\to\mathbb C\}_{N\in\mathbb N}$ be continuous quadratic forms such that $\sup_{N\in\mathbb N}|Q_N(z)|<\infty$ for every $z\in\mathcal Z$. Then there is a continuous seminorm $\rho$ on $\mathcal Z$ such that
\begin{equation*}
\sup_{N\in\mathbb N}|Q_N(z)|\le\rho(z)^2\qquad(z\in\mathcal Z).
\end{equation*}
\end{lemma}

\begin{proof}
By continuity of each $Q_N$, for each $r\in\mathbb N$ the set
\begin{equation*}
T_r=\left\{z\in\mathcal Z:|Q_N(z)|\le r\text{ for all }N\in\mathbb N\right\}
\end{equation*}
is closed. By the Baire category theorem and $\mathcal Z=\bigcup_{r\in\mathbb N}T_r$, some $T_k$ has nonempty interior, so there are a continuous seminorm $\rho_0$ on $\mathcal Z$ and $z_0\in T_k$ such that
\begin{equation*}
|Q_N(z_0+z)|\le k\qquad(N\in\mathbb N)\quad\text{whenever }\rho_0(z)\le1.
\end{equation*}
For $\rho_0(z)\le1$, the parallelogram identity $Q_N(z_0+z)+Q_N(z_0-z)=2Q_N(z)+2Q_N(z_0)$ gives
\begin{equation*}
|Q_N(z)|\le|Q_N(z_0)|+{|Q_N(z_0+z)|+|Q_N(z_0-z)|\over2}\le2k.
\end{equation*}
If $\rho_0(z)>0$, put $z'=z/\rho_0(z)$. By homogeneity,
\begin{equation*}
|Q_N(z)|=\rho_0(z)^2|Q_N(z')|\le2k\rho_0(z)^2.
\end{equation*}
If $\rho_0(z)=0$, then $\rho_0(tz)=0\le1$ for all $t>0$, so
\begin{equation*}
|Q_N(z)|=\inf_{t>0}{|Q_N(tz)|\over t^2}\le\inf_{t>0}{2k\over t^2}=0.
\end{equation*}
These prove the lemma with $\rho=(2k)^{1/2}\rho_0$.
\end{proof}

For a compact interval $I\subset(0,1)$, let
\begin{equation*}
\mathcal D(I)=\left\{V\in C^\infty(\mathbb R):\operatorname{supp}V\subset I\right\},\qquad\|V\|_{C^\ell}=\max_{0\le j\le\ell}\left\|V^{(j)}\right\|_{L^\infty}\quad(\ell\ge0).
\end{equation*}
Then $\mathcal D(I)$ is a Fr\'echet space with the seminorms $\|\cdot\|_{C^\ell}$.

\begin{lemma}\label{lem:uniform-goldbach}
Assume \eqref{eq:weighted-Goldbach} for every $W\in C_c^\infty((0,1))$. Then, for every compact interval $I\subset(0,1)$ and every $\varepsilon>0$, there are $C_{\varepsilon,I}>0$ and $\ell_{\varepsilon,I}\in\mathbb Z_{\ge0}$ such that, for all $N\ge1$ and all $V\in\mathcal D(I)$,
\begin{equation}\label{eq:weighted-Goldbach-uniform}
\left|R_V^+(N,N)-N\mathfrak S(N)(V*\overline V)(1)\right|\le C_{\varepsilon,I}\|V\|_{C^{\ell_{\varepsilon,I}}}^2N^{1/2+\varepsilon}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $I$ and $\varepsilon$. For $N\ge1$ and $V\in\mathcal D(I)$, put
\begin{equation*}
Q_N(V)=N^{-1/2-\varepsilon}\left(\sum_{m+n=N}\Lambda(m)\Lambda(n)V\left({m\over N}\right)\overline{V\left({n\over N}\right)}-N\mathfrak S(N)\int_0^1V(u)\overline{V(1-u)}\mathrm d u\right).
\end{equation*}
Each $Q_N$ is a continuous quadratic form on $\mathcal D(I)$, with $|Q_N(V)|\ll_N\|V\|_{C^0}^2$. Since $\mathcal D(I)\subset C_c^\infty((0,1))$, \eqref{eq:weighted-Goldbach} gives $\sup_N|Q_N(V)|<\infty$. By \autoref{lem:uniform-boundedness}, there is a continuous seminorm $\rho$ on $\mathcal D(I)$ such that $\sup_N|Q_N(V)|\le\rho(V)^2$, and by continuity of $\rho$ there are $K>0$ and $\ell$ with $\rho\le K\|\cdot\|_{C^\ell}$, so
\begin{equation*}
\left|R_V^+(N,N)-N\mathfrak S(N)(V*\overline V)(1)\right|\le K^2\|V\|_{C^\ell}^2N^{1/2+\varepsilon}\qquad(V\in\mathcal D(I),\ N\ge1),
\end{equation*}
which is \eqref{eq:weighted-Goldbach-uniform} with $C_{\varepsilon,I}=K^2$ and $\ell_{\varepsilon,I}=\ell$.
\end{proof}

\begin{proof}[Proof of \autoref{prop:congruence-goldbach}]
If $\operatorname{supp}W\subset(0,1)$, then only $k=1$ contributes to $B_W^+(N,N)$, so $B_W^+(N,N)=R_W^+(N,N)$. Since also $(W*\overline W)(k)=0$ for $k\ge2$, (ii)$\Rightarrow$(iii) is the case $X=N$ of \eqref{eq:congruence-HL} for such $W$, and (i)$\Rightarrow$(ii) follows from
\begin{equation*}
B_W^+(X,N)=\sum_{k\ge1}R_W^+(X,kN)
\end{equation*}
and the observation that only $k\ll X/N$ contribute to the sum, so that, for $1\le X\le N^2$, the error is
\begin{equation*}
\ll{X\over N}X^{\frac12+\varepsilon}\le X^{3/2}N^{-1+2\varepsilon}.
\end{equation*}
For (iii)$\Rightarrow$(i), let $\operatorname{supp}W\subset[a,b]$ with $0<a<b$. By \autoref{lem:uniform-goldbach}, (iii) gives \eqref{eq:weighted-Goldbach-uniform}. Both sides of \eqref{eq:sum-HL} vanish unless $2aX\le h\le2bX$, so we may assume this. If $m+n=h$ and $W(m/X)\overline{W(n/X)}\ne0$, then $m,n\ge aX$, so
\begin{equation*}
{m\over h},{n\over h}\in\left[{aX\over h},1-{aX\over h}\right]\subset\left[{a\over2b},1-{a\over2b}\right]=I_0.
\end{equation*}
Put $I=[{a\over 4b},1-{a\over 4b}]$, a compact subinterval of $(0,1)$, and fix $\eta\in\mathcal D(I)$ with $\eta=1$ on $I_0$, depending only on $a$ and $b$. With $\lambda=h/X\in[2a,2b]$, put $V_\lambda(u)=\eta(u)W(\lambda u)$, so $V_\lambda\in\mathcal D(I)$. Since $W(m/X)=W(\lambda m/h)$ and $\eta=1$ at $m/h$ and $n/h$ for every pair that contributes,
\begin{equation*}
R_W^+(X,h)=R_{V_\lambda}^+(h,h).
\end{equation*}
If $W(\lambda u)\overline{W(\lambda(1-u))}\ne0$, then $u\in[\frac a\lambda,1-\frac a\lambda]\subset I_0$, so
\begin{equation*}
\begin{aligned}
h\mathfrak S(h)(V_\lambda*\overline{V_\lambda})(1)&=h\mathfrak S(h)\int_0^1W(\lambda u)\overline{W(\lambda-\lambda u)}\mathrm d u\\
&={h\over\lambda}\mathfrak S(h)(W*\overline W)(\lambda)=X\mathfrak S(h)(W*\overline W)\left({h\over X}\right).
\end{aligned}
\end{equation*}
By the Leibniz rule and $\lambda\le2b$,
\begin{equation*}
\left\|V_\lambda^{(j)}\right\|_{L^\infty}\le\sum_{r=0}^j\binom jr\left\|\eta^{(j-r)}\right\|_{L^\infty}\lambda^r\left\|W^{(r)}\right\|_{L^\infty}\ll\max_{0\le r\le j}\left\|W^{(r)}\right\|_{L^\infty}.
\end{equation*}
Applying \autoref{lem:uniform-goldbach} to $V_\lambda$ with $N=h$ and using $h\le2bX$,
\begin{equation*}
\left|R_W^+(X,h)-X\mathfrak S(h)(W*\overline W)\left({h\over X}\right)\right|\le C_{\varepsilon,I}\left\|V_\lambda\right\|_{C^{\ell_{\varepsilon,I}}}^2h^{1/2+\varepsilon}\ll X^{1/2+\varepsilon},
\end{equation*}
uniformly for $2aX\le h\le2bX$. This is \eqref{eq:sum-HL}.
\end{proof}

\begin{proof}[Proof of \autoref{prop:HL-FG}]
By \autoref{lem:FG-difference}, it suffices to prove \eqref{eq:difference-HL} uniformly for $X^{1/2}\le N\ll X$. Under \HLminus, only the $\ll X/N$ multiples $kN\ll X$ contribute to $B_W^-(X,N)$, and for $N\ge X^{1/2}$,
\begin{equation*}
B_W^-(X,N)-2X\sum_{k\ge1}\mathfrak S(kN)\operatorname{Re}J_W\left({kN\over X}\right)\ll{X\over N}X^{1/2+\varepsilon}\le X^{3/2}N^{-1+2\varepsilon}.
\end{equation*}
This is \eqref{eq:difference-HL} with $2\varepsilon$ in place of $\varepsilon$.
\end{proof}

\subsection{Ramp range}\label{subsec:proofs-ramp}

\begin{proof}[Proof of \autoref{lem:reflection}]
We have
\begin{equation*}
\int_{\mathbb R}|f_-(t)|^2\mathrm d t=\int_{\mathbb R}|f(t)|^2\mathrm d t,\qquad\widehat{f_-}(\xi)=\widehat f(-\xi).
\end{equation*}
By \eqref{eq:W-f}, the weight corresponding to $f_-$ is
\begin{equation*}
{u^{-1/2}\over2\pi}\widehat f\left(-{\log u\over2\pi}\right)=u^{-1}\cdot{(1/u)^{-1/2}\over2\pi}\widehat f\left({\log(1/u)\over2\pi}\right)=u^{-1}W(1/u)=W_-(u).
\end{equation*}
The first two identities follow from \eqref{eq:N-def} and \eqref{eq:spike}. For the last identity, $\{\gamma_{\overline\chi^*}\}=\{-\gamma_{\chi^*}\}$ with multiplicity, and $\chi\mapsto\overline\chi$ permutes the odd characters modulo $N$. Hence
\begin{equation*}
\begin{aligned}
K_f^-(-\alpha,N)&=\left\langle\left|\sum_{\gamma_{\overline\chi^*}}f(\gamma_{\overline\chi^*})N^{-i\alpha\gamma_{\overline\chi^*}}\right|^2\right\rangle_N^-\\
&=\left\langle\left|\sum_{\gamma_{\chi^*}}f_-(\gamma_{\chi^*})N^{i\alpha\gamma_{\chi^*}}\right|^2\right\rangle_N^-=K_{f_-}^-(\alpha,N).
\end{aligned}\qedhere
\end{equation*}
\end{proof}

\begin{proof}[Proof of \autoref{prop:ramp}]
Since $W$ has compact support, $R_W^\pm(X,h)=0$ unless $|h|\ll X$.

(a) For $\alpha\in[0,1)$, we have $N^\alpha=o(N)$, so $B_W^-(N^\alpha,N)=B_W^+(N^\alpha,N)=0$ for large $N$, and \autoref{lem:FF-primes} is \eqref{eq:FF-ramp-proved}.

(b) Let $0\le\alpha\le1$. Put $X=N^\alpha$, so $1\le X\le N$. We bound the terms of \autoref{lem:FF-primes} other than $S_f^-(\alpha,N)+\alpha\mathcal N_f(N)$. Clearly $M_W\ll1$. Since $X\le N$, the terms $R_W^\pm(X,kN)$ in $B_W^\pm(X,N)$ vanish unless $k\ll X/N\le1$. By an upper-bound sieve (e.g. Halberstam--Richert \cite[Theorem~3.11]{HalberstamRichertSieve1974}), one has for $0<h\ll X$ that
\begin{equation*}
\sum_{n\ll X}\Lambda(n)\Lambda(n+h)\ll X\mathfrak S(h)+\sqrt X(\log 2X)^2
\end{equation*}
and
\begin{equation*}
\sum_{\substack{m,n\ll X\\ m+n=h}}\Lambda(m)\Lambda(n)\ll X\mathfrak S(h)+\sqrt X(\log 2X)^2,
\end{equation*}
in which $\sqrt X(\log 2X)^2$ comes from the proper prime powers.

Because $\mathfrak S(h)\ll\log\log 3h$ and $k\ll1$,
\begin{equation*}
{\left|B_W^-(X,N)\right|+\left|B_W^+(X,N)\right|\over X}\ll\log\log 3N+{(\log 2X)^2\over\sqrt X}\ll\log\log 3N.
\end{equation*}
Finally, the error of \autoref{lem:FF-primes} is $O(\log N|\widehat f(-{\alpha\log N\over2\pi})|+\log\log 3N)$ for $0\le\alpha\le1$, which gives \eqref{eq:FF-leading}.
\end{proof}

\begin{proof}[Proof of \autoref{lem:S-size}]
This follows from the second identity of \autoref{lem:family-conductor} with $q=N$.
\end{proof}

\subsection{Plateau range}\label{subsec:proofs-plateau}

\begin{proof}[Proof of \autoref{lem:H-evaluated}]
Take $X=N^\alpha$ and subtract (b) from (a) of \autoref{lem:SS-W}. Then $\log(X/N)=(\alpha-1)\log N$, and
\begin{equation*}
\left({N\over X}\right)^{1/2}X^\varepsilon=N^{-(\alpha-1)/2+\alpha\varepsilon},\qquad(\log\log 3X)^3\ll(\log\log 3N)^3,
\end{equation*}
which gives the first expansion after renaming $\varepsilon$. The second part follows from $\|W\|_{L^2}^2\log N=\mathcal N_f(N)$ and \autoref{lem:mertens-q}.
\end{proof}

\begin{proof}[Proof of \autoref{prop:odd-plateau}]
Put $X=N^\alpha$ with $\alpha\in[1,2)$. Then $S_f^-(\alpha,N)=0$ for large $N$ and the error of \autoref{lem:FF-primes} is $O(N^{-\alpha/2+\varepsilon})$, which is $O(N^{\alpha/2-1+\varepsilon})$ since $\alpha\ge1$. Since $X^{1/2}\le N\le X$, \FG{} and \autoref{lem:FG-difference} give
\begin{equation*}
{B_W^-(X,N)\over X}=2\sum_{k\ge1}\mathfrak S(kN)\operatorname{Re}J_W\left({kN\over X}\right)+O\left(N^{\alpha/2-1+\varepsilon}\right).
\end{equation*}
Substituting this into \eqref{eq:FF-correlations} gives \eqref{eq:odd-plateau}.
\end{proof}

\begin{proof}[Proof of \autoref{cor:FF-HL}]
Put $X=N^\alpha$. By \autoref{prop:odd-plateau}, \eqref{eq:FF-H} is equivalent to
\begin{equation*}
{B_W^+(X,N)\over X}=\sum_{k\ge1}\mathfrak S(kN)(W*\overline W)\left({kN\over X}\right)+O\left(N^{\alpha/2-1+\varepsilon}\right).
\end{equation*}
Since $XN^{\alpha/2-1+\varepsilon}=X^{3/2}N^{-1+\varepsilon}$, this is \eqref{eq:congruence-HL}, which \HLplus{} implies by \autoref{prop:congruence-goldbach}. Conversely, its case $\alpha=1$ is (iii) of \autoref{prop:congruence-goldbach}, since $B_W^+(N,N)=R_W^+(N,N)$ and $(W*\overline W)(k)=0$ for $k\ge2$ when $\operatorname{supp}W\subset(0,1)$.
\end{proof}

\begin{proof}[Proof of \autoref{prop:goldbach-FF}]
Let $W\in C_c^\infty((0,1))$. If $W(m/N)\overline{W(n/N)}\ne0$, then $|m-n|<N$ and $0<m+n<2N$. Hence $B_W^-(N,N)=0$, and only $k=1$ contributes to $B_W^+(N,N)$, so $B_W^+(N,N)=R_W^+(N,N)$. For large $N$, $S_f^-(1,N)=0$ and the error of \eqref{eq:FF-correlations} at $\alpha=1$ is $O(N^{-1/2+\varepsilon})$. Thus \eqref{eq:FF-correlations} at $\alpha=1$ is \eqref{eq:Goldbach-FF}. The argument does not use the parity of $N$.
\end{proof}

\section{Further remarks}\label{sec:further}

\subsection{The even form factor}\label{subsec:even}

Using what we have developed for the odd form factor, it is possible to develop a parallel theory for the even form factor $K_f^+$. There are two routes. First, the proof of \autoref{lem:FF-primes}, applied to the even case of \autoref{lem:FF-expansion}, gives
\begin{equation*}
\begin{aligned}
K_f^+(\alpha,N)&=S_f^+(\alpha,N)+{G_W(N^\alpha,N)+B_W^+(N^\alpha,N)\over N^\alpha}-{|\psi_W(N^\alpha,\chi_0)|^2\over N^\alpha\varphi(N)}\\
&\quad+O\left(\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|+\min\left(\log\log 3N,N^{\varepsilon-\alpha/2}\right)\right),
\end{aligned}
\end{equation*}
and the arguments of \autoref{sec:proofs} can be repeated.

Second, consider the unnormalized \emph{full form factor}
\begin{equation*}
K_f(\alpha,N)=\left\langle\left|\sum_{\gamma_{\chi^*}}f(\gamma_{\chi^*})N^{i\alpha\gamma_{\chi^*}}\right|^2\right\rangle_N=\frac12\left(K_f^+(\alpha,N)+K_f^-(\alpha,N)\right),
\end{equation*}
whose normalized analog is likewise $K_f(\alpha,N)/\mathcal N_f(N)$. Results on $K_f^-$ transfer to $K_f^+=2K_f-K_f^-$, so it suffices to understand $K_f$, which is governed by the Hooley variance. Put $X=N^\alpha$. Since $\langle\cdot\rangle_N=\frac12(\langle\cdot\rangle_N^++\langle\cdot\rangle_N^-)$, averaging the two cases of \autoref{lem:FF-expansion} and using \eqref{eq:G-characters} gives, uniformly for $\alpha\ge0$,
\begin{equation}\label{eq:full-hooley}
\begin{aligned}
K_f(\alpha,N)
&=S_f(\alpha,N)+{G_W(X,N)\over X} \\
&+O\left(\log N\left|\widehat f\left(-{\alpha\log N\over2\pi}\right)\right|+\min\left(1,N^{\varepsilon-\alpha/2}\right)\right).
\end{aligned}
\end{equation}
Under \FG, let $\alpha$ lie in a compact subset of $[1,2)$, so that $X^{1/2}\le N\le X$. For large $N$, $S_f(\alpha,N)=0$ and the error above is $O(N^{\alpha/2-1+\varepsilon})$, so inserting \eqref{eq:FG-variance} gives
\begin{equation*}
\begin{aligned}
K_f(\alpha,N)&=\alpha\mathcal N_f(N)+M_W+2\sum_{k\ge1}\mathfrak S(kN)\operatorname{Re}J_W\left({kN\over X}\right)\\
&\quad-{X\over\varphi(N)}\left|f\left(-\frac i2\right)\right|^2+O\left(N^{\alpha/2-1+\varepsilon}\right).
\end{aligned}
\end{equation*}
For $1<\alpha<2$, (a) of \autoref{lem:SS-W} evaluates the singular-series sum, whose main term cancels the term $X\varphi(N)^{-1}|f(-\frac i2)|^2$ and gives
\begin{equation*}
\begin{aligned}
K_f(\alpha,N)&={1\over2\pi}\left(\log N-\gamma_0-\log2\pi-\sum_{p\mid N}{\log p\over p-1}\right)\int_{\mathbb R}|f(t)|^2\mathrm d t\\
&\quad+M_W+T_W+O\left(N^{-(\alpha-1)/2+\varepsilon}+N^{\alpha/2-1+\varepsilon}\right),
\end{aligned}
\end{equation*}
so $K_f(\alpha,N)\sim\mathcal N_f(N)$.

\subsection{Hooley's conjecture for composite moduli}\label{subsec:hooley-composite}

The relation \eqref{eq:full-hooley} extends \cite[Theorem~1]{LiuPairCorrelationHooley2026} to arbitrary moduli. Consequently, the correspondence between Hooley's conjecture and the CUE prediction of the form factor in the plateau range, established in \cite[Theorem~3]{LiuPairCorrelationHooley2026} for prime moduli, holds for composite moduli as well.

\begin{theorem*}
Let $W\in C_c^\infty((0,\infty))$ and fix $B\ge1$. The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $G_W(X,N)\sim\|W\|_{L^2}^2X\log N$ as $X\to\infty$, uniformly for $X^{1/B}\le N\le X$.
\item $K_f(\alpha,N)\sim\mathcal N_f(N)$ as $N\to\infty$, uniformly for $1\le\alpha\le B$.
\end{enumerate}
\end{theorem*}

\begin{proof}
Put $X=N^\alpha$, so that $1\le\alpha\le B$ exactly when $X^{1/B}\le N\le X$. For $\alpha\ge1$ and large $N$, $S_f(\alpha,N)=0$ and the error term of \eqref{eq:full-hooley} is $O(1)$, while $\mathcal N_f(N)=\|W\|_{L^2}^2\log N$ by \eqref{eq:plancherel}. Hence \eqref{eq:full-hooley} gives
\begin{equation*}
{K_f(\alpha,N)\over\mathcal N_f(N)}={G_W(X,N)\over\|W\|_{L^2}^2X\log N}+o(1)
\end{equation*}
uniformly for $1\le\alpha\le B$, and the two asymptotics are equivalent.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}